\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{
  pdftitle={A Zero-Float Computer-Assisted Lower Bound of 0.24 for Moser's Convex Worm Problem},
  pdfauthor={Fashen Ren, Shibo Zheng},
  pdfsubject={MSC 2020: 52A38 (Primary); 52A10, 52A40, 65G20 (Secondary)},
  pdfkeywords={Moser's worm problem, universal convex cover, discrete geometry, mixed area, Minkowski sum, interval arithmetic, computer-assisted proof}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\W}{\mathcal{W}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Pcal}{\mathcal{P}}
\newcommand{\Fcal}{\mathcal{F}}
\newcommand{\norm}[1]{\left\lVert #1 \right\rVert}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\width}{\operatorname{width}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\bpoly}{b_{\mathrm{poly}}}
\newcommand{\DBW}{D_{\mathrm{BW}}}
\newcommand{\Wcal}{W_{\mathrm{cal},24}}
\newcommand{\UK}{U_{\mathrm{Keller}}}
\newcommand{\CK}{C_{\mathrm{Keller}}}
\newcommand{\Usq}{U_{\square}}
\newcommand{\astar}{\alpha_\star}

\title{\textbf{A Zero-Float Computer-Assisted Lower Bound of $0.24$\\for Moser's Convex Worm Problem}}
\author{Fashen Ren\thanks{Email: \texttt{fren483@connect.hkust-gz.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4822-8620}{\texttt{0009-0006-4822-8620}}.} \and Shibo Zheng\thanks{Email: \texttt{2023151610075@stu.scu.edu.cn}. ORCID: \href{https://orcid.org/0009-0006-4347-0098}{\texttt{0009-0006-4347-0098}}.}}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every convex set $C \subset \R^2$ containing a congruent copy (reflections allowed) of every unit-length rectifiable arc has area $\lambda_2(C) \ge 0.24$; no compactness, closedness, boundedness, or symmetry of $C$ is assumed. Hence
\[
  M_{+} \;\ge\; \alpha = M_{\pm} \;\ge\; 0.240000000000,
\]
where $M_{\pm}$ and $M_{+}$ denote the infimal areas of convex universal covers under the full isometry group $E(2)$ and under its orientation-preserving subgroup $SE(2)$, respectively. This improves Keller's September 2026 lower bound $\alpha \ge 0.239$ and exceeds the area ($\approx 0.23943903$) of the best numerical placement recorded by Keller for his four-worm witness family $\{L, T, \UK, \CK\}$. For the orientation-preserving version without reflections ($SE(2)$), stronger lower bounds are already known: $M_{+} \ge 0.2414$ (Tomar, October 2026) and $M_{+} \ge 0.244450$ (Cutler, December 2026).

The proof uses an explicit family $\W_{26}$ of $26$ unit-length polygonal arcs: Keller's four worms, a right-angle square stapler worm $\Usq$, a $24$-segment rational broadworm $\Wcal$ certified to have minimum width $\bpoly \ge 0.438683098484$, and $20$ rational-parameter cap-worms. An analytical reduction extending Keller's framework brings the problem to finitely many compact parameter boxes, which are eliminated by three exact mechanisms:
(i)~$1$D mixed-area grids with explicit Lipschitz bounds, together with a $3$D joint mixed-area octree covering the middle $67.5\%$ of the triangle orientation domain;
(ii)~a \emph{Broadworm Width-Deficit Certificate}, which adds an area surplus $\frac{c}{2}(\bpoly - w_P(u))$ whenever a supporting polygon $P$ has width $w_P(u) < \bpoly$; and
(iii)~a coupled $9$D $\to$ lazy $12$D multiaffine shoelace certification that activates $\Usq$ inside Keller's four-worm valley. Verification has two layers: a prover that emits static binary certificates, and a standalone checker using only signed $128$-bit integer arithmetic---no floating-point types and no search heuristics---that re-checks every computational step of the proof, replaying the certificates.



\smallskip\noindent
\textbf{Code and certificates.} \url{https://github.com/nut109/moser-worm-02400-lower-bound} (Zenodo archive: \href{https://doi.org/10.5281/zenodo.25318256}{\texttt{doi:10.5281/zenodo.25318256}}).
\end{abstract}

\section{Introduction and Main Result}\label{sec:intro}

In 1966, Leo Moser~\cite{Moser1966} posed the \emph{worm problem}: determine the infimal area of a planar region capable of containing a congruent copy of every rectifiable curve (``worm'') of length~$1$. Let $\lambda_2$ denote $2$-dimensional Lebesgue measure on $\R^2$ (we also write $\area(X) := \lambda_2(X)$), and define the family of all unit-length rectifiable planar arcs by
\[
  \mathcal{A}_1 \;:=\; \bigl\{\gamma([0,1]) \subset \R^2 : \gamma \colon [0,1] \to \R^2 \text{ rectifiable},\; \len(\gamma) = 1\bigr\}.
\]
Every convex subset $C \subset \R^2$ is Lebesgue measurable. For the central \emph{convex} worm problem---in which covers are required to be convex, with no compactness, closedness, boundedness, or symmetry assumptions imposed (arbitrary non-convex measurable covers are not treated here)---define the optimal universal cover areas under the full Euclidean isometry group $E(2) = \R^2 \rtimes O(2)$ (translations, rotations, and reflections) and its orientation-preserving subgroup $SE(2) = \R^2 \rtimes SO(2)$ (translations and rotations only) by
\begin{align*}
  \alpha \;=\; M_{\pm} &\;:=\; \inf\bigl\{\lambda_2(C) : C \subset \R^2 \text{ convex},\; \forall\,\Gamma \in \mathcal{A}_1\;\exists\, g \in E(2),\; g(\Gamma) \subseteq C\bigr\}, \\
  M_{+} &\;:=\; \inf\bigl\{\lambda_2(C) : C \subset \R^2 \text{ convex},\; \forall\,\Gamma \in \mathcal{A}_1\;\exists\, g \in SE(2),\; g(\Gamma) \subseteq C\bigr\}.
\end{align*}

On the upper-bound side, among convex covers, Norwood, Poole, and Laidacker~\cite{NPL1992} obtained $0.27524$ and Wang~\cite{Wang2006} obtained $0.270912$. Wetzel~\cite{Wetzel1973} conjectured that a $30^\circ$ circular sector of unit radius (area $\pi/12 \approx 0.261799$) is a universal cover, a conjecture settled by Panraksa and Wichiramala~\cite{PanraksaWichiramala2021} in 2021. (The cover of area $0.260437$ of Norwood and Poole~\cite{NorwoodPoole2003} is non-convex.) Keller~\cite{Keller2026} recently reduced the convex upper bound sharply to $0.24633\dots$ via an explicit quadrilateral cover. On the lower-bound side, Khandhawit, Pagonakis, and Sriswasdi~\cite{KPS2013} established the long-standing benchmark $\alpha \ge 0.232239$ by minimizing the convex-hull area of a unit segment, an equilateral two-link worm, a U-shaped worm with a rectangular hull, and a broadworm. In September 2026, Mazur~\cite{Mazur2026} proved $M_{\pm}, M_{+} > 0.23743658$ from a unit segment, an equilateral two-link worm and an achiral cap worm via mixed areas (an unrefereed preprint with Lean-checked pointwise inequalities), and Ethan Keller~\cite{Keller2026} proved $\alpha \ge 0.239$ in Lean~4 using an explicit four-worm witness family $\{L, T, \UK, \CK\}$. For the orientation-preserving variant without reflections ($SE(2)$), larger lower bounds have been established: Tejasvi Singh Tomar~\cite{Tomar2026} proved $M_{+} \ge 0.2414$ in Lean~4 (October 2026), and David Owen Horace Cutler~\cite{Cutler2026} subsequently obtained $M_{+} \ge 0.244450$ via a computer-assisted proof (December 2026). The present work improves the lower bound for the full Euclidean isometry group $E(2)$ (reflections allowed), where $\alpha = M_{\pm} \le M_{+}$.

Keller's four-worm family $\{L, T, \UK, \CK\}$, however, cannot reach $0.24$: Keller records a joint placement, found numerically~\cite[Fig.~2]{Keller2026}, whose convex hull $H^*$ has area approximately $0.23943903 < 0.24$ (in our parametrization, by our own computation, it lies near $\phi_T \approx 0.996\text{\,rad}$), so no argument using only these four worms can certify more. Crossing $0.23943903$---and reaching $0.240000000000$---therefore requires breaking three distinct geometric bottlenecks simultaneously:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{The four-worm valley $H^*$ near $\phi_T \approx 0.996$.} Adding the right-angle square stapler worm $\Usq$ (whose convex hull $[-\frac{1}{6}, \frac{1}{6}]^2$ has $D_4$ symmetry, reducing its rotation domain to $[0, \frac{\pi}{2}]$) pierces the acute wedge of $H^*$ and, in floating-point experiments, lifts the five-worm minimum around $H^*$ above $0.2405$; near $\phi_T \approx 0.8825$ it still dips numerically to $0.239956$, a gap that item~(3) closes (Remark~\ref{rem:handoff}).
  \item \emph{The $1$D mixed-area plateau on $\theta \in [0.170, 0.220]$.} Independent $L$/$T$ mixed-area bounds against arch cap-worms drop below $0.2400$ below $\theta = 0.220$, whereas evaluating the \emph{joint} support function of $\conv(L \cup (t_T + R(\theta)T))$ inside an exhaustive $3$D octree over $(\theta, t_{T,x}, t_{T,y})$ seals $[0.170, 0.220] \ge 0.2400$ in seconds.
  \item \emph{High-dimensional $9$D pruning near $0.2400$.} Pure polygon-area bounds on $\{L, T, \UK, \CK\}$ are sluggish near the $0.2400$ level set. Incorporating an explicit \emph{Broadworm Width-Deficit Certificate} (Lemma~\ref{lem:wdef}) directly couples $\Wcal$'s certified minimum width $\bpoly \ge 0.438683098484$ into the $9$D multiaffine polynomial lower bound whenever a hull candidate is narrower than $\bpoly$ along a supporting direction.
\end{enumerate}

Our proof builds on two recent frameworks. From Keller~\cite{Keller2026} we take the normalization of placements, the polygon area bounds for signed shoelace expressions, and the certification of placement boxes by multiaffine polynomial bounds and finite subdivision. The mixed-area bounds of Section~\ref{sec:regionM} follow Mazur~\cite{Mazur2026}. New here are the fifth core worm $\Usq$ with its lazy $12$D lifting; the broadworm $\Wcal$ and the Broadworm Width-Deficit Certificate (Lemma~\ref{lem:wdef}); the twenty rational cap-worms and the $3$D joint mixed-area octree for Region~M0; and the exact integer implementation with its certificate checker.

\begin{theorem}[Unconditional lower bound $\alpha \ge 0.24$ for Moser's convex worm problem]\label{thm:main}
Let $C \subset \R^2$ be any convex set (not assumed closed, bounded, or symmetric). If for every polygonal arc $W$ in the explicit $26$-worm witness family $\W_{26} \subset \mathcal{A}_1$ constructed in Section~\ref{sec:witnesses} there exists a Euclidean isometry $g_W \in E(2) = \R^2 \rtimes O(2)$ such that $g_W(W) \subseteq C$, then
\begin{equation}\label{eq:main-bound}
  \lambda_2(C) \;\ge\; \astar \;:=\; \frac{240000000000}{1000000000000} \;=\; 0.240000000000.
\end{equation}
In particular, $\alpha = M_{\pm} \ge 0.240000000000$.
\end{theorem}

\begin{corollary}[Orientation-preserving universal covers]\label{cor:Mplus}
Under the orientation-preserving rigid motion group $SE(2) = \R^2 \rtimes SO(2)$, every $SE(2)$-cover is in particular an $E(2)$-cover, so Theorem~\ref{thm:main} immediately yields $M_{+} \ge M_{\pm} \ge 0.240000000000$ (subsumed for $M_{+}$ by the stronger $SE(2)$-specific bounds $M_{+} \ge 0.2414$ of Tomar~\cite{Tomar2026} and $M_{+} \ge 0.244450$ of Cutler~\cite{Cutler2026}).
\end{corollary}

\begin{remark}[Two-layer certification, static certificates, and reproducibility]\label{rem:status}
Theorem~\ref{thm:main} reduces seamlessly to six regions of the symmetry-reduced triangle angle $\phi_T \in [0, \pi/3]$: Regions~M1 and~M0 (comprising the middle regime~M) plus the four sliver partitions L, R1, R2A, and R2B. To minimize the trusted computing base (TCB), verification is decoupled into two layers:
\begin{enumerate}[label=(\alph*), leftmargin=2.0em, itemsep=1pt, topsep=2pt]
  \item \emph{Online prover / static certificate emitter} (\texttt{code/seal\_02400\_exact.cpp} and \texttt{code/emit\_cert.cpp}): performs the $3$D and coupled $9$D $\to$ Lazy-$12$D search ($507.42\text{\,s}$ online; $60{,}745{,}294$ exact leaves) and serializes compact, topologically ordered binary proof certificates (\texttt{MW24CERT}~v1, totaling $969\text{\,MB}$ compressed as five \texttt{.bin.gz} archives).
  \item \emph{Standalone zero-float verifier} (\texttt{code/verify\_cert.cpp}, pure C++17 \texttt{<thread>}, zero external libraries): contains \emph{no} \texttt{double}, \texttt{float}, \texttt{<cmath>}, convex-hull construction, Frank--Wolfe solver, or heuristic search. It certifies $\Wcal$ and all $9$ Region~M1 slabs directly from scratch and replays all five gzipped static certificates (\texttt{gzip -dc cert\_*.bin.gz | ./verify\_cert * -}) in $255.40\text{\,s}$ ($4.26\text{\,min}$) on a $122$-core AMD EPYC~9354 server, enforcing exact topological coverage and full-binary-tree conservation; the checker shares its exact-arithmetic kernel (fixed-point primitives, trigonometric enclosures, vertex setup) with the prover.
\end{enumerate}
All provenance-stamped logs (\texttt{logs/}), the Region~M0 certificate (\texttt{certs/cert\_M0.bin.gz}, $23\text{\,KB}$), zero-shared-code Python checks (\texttt{checks/}), and both SHA-256 manifests (\texttt{SHA256SUMS} and \texttt{CERT\_SHA256SUMS}) are archived in the companion repository; all five compressed static certificates are attached to Release~\texttt{v1.1.0} (see ``Code and data availability'' at the end of Appendix~\ref{app:audit}).
\end{remark}

\paragraph{Organization of the paper.}
Section~\ref{sec:witnesses} specifies all $26$ explicit unit-length polygonal worms in $\W_{26}$. Section~\ref{sec:symmetry} adapts Keller's normalization and chord bound~\cite{Keller2026} to obtain the $E(2)$ chirality normalization (Lemma~\ref{lem:sym}) and the broadworm diameter and centroid bounds (Lemma~\ref{lem:diam}). Section~\ref{sec:regionM} proves the arch Minkowski decomposition (Lemma~\ref{lem:minkowski}), its global Lipschitz bound (Lemma~\ref{lem:lip}), and the completed exact certifications of Region~M1 (Proposition~\ref{prop:M1}) and Region~M0 (Proposition~\ref{prop:M0}). Section~\ref{sec:slivers} recalls from Keller~\cite{Keller2026} the three signed-shoelace soundness criteria, including the unconditional $m \in \{3,4,5\}$ bound (Lemma~\ref{lem:shoelace}), proves the Broadworm Width-Deficit Certificate (Lemma~\ref{lem:wdef}), and extends Keller's local-centered multiaffine quadratic lower bound to four bodies and width-deficit terms (Lemma~\ref{lem:multiaffine}), followed by the $9$D $\to$ Lazy-$12$D branch-and-bound certification (Proposition~\ref{prop:slivers}) and the proof of Theorem~\ref{thm:main} (and hence Corollary~\ref{cor:Mplus}). Section~\ref{sec:concluding} offers brief concluding remarks. Appendix~\ref{app:interval} summarizes the zero-float \texttt{\_\_int128} arithmetic and soundness invariants, and Appendix~\ref{app:audit} provides the lemma-to-code audit map and SHA-256 manifest.

\section{The Explicit \texorpdfstring{$26$}{26}-Worm Witness Family \texorpdfstring{$\W_{26}$}{W26}}\label{sec:witnesses}

A planar polygonal arc $W = (p_0, p_1, \dots, p_k)$ with Euclidean length $\len(W) = \sum_{i=1}^k \norm{p_i - p_{i-1}}_2 \le 1$ is a valid witness worm: if $\len(W) < 1$, traversing back and forth along the terminal segment extends it to a rectifiable curve of exact length~$1$ with the same point set, so any universal convex cover $C$ contains an $E(2)$-copy $g_W(W) \subseteq C$ and hence $\conv(g_W(W)) \subseteq C$. Throughout, write $e_\theta := (\cos\theta, \sin\theta)$ and denote the coordinate reflections by $\sigma_x(x,y) := (-x, y)$ and $\sigma_y(x,y) := (x, -y)$.

\subsection{Five Core Polygonal Worms}

\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=2pt]
  \item \textbf{Unit segment $L$ (achiral, $1$ segment):} vertices $v_0 = (-\frac{1}{2}, 0)$, $v_1 = (\frac{1}{2}, 0)$; $\len(L) = 1$.
  \item \textbf{Equilateral two-bar worm $T$ (achiral, $2$ segments):} three vertices
  \[
    v_2 = \left(-\frac{1}{4}, -\frac{\sqrt{3}}{12}\right), \qquad
    v_3 = \left(\frac{1}{4}, -\frac{\sqrt{3}}{12}\right), \qquad
    v_4 = \left(0, \frac{\sqrt{3}}{6}\right),
  \]
  connected along the path $v_2 \to v_4 \to v_3$ (two segments of length $\frac{1}{2}$, total length~$1$). The arc satisfies $\sigma_x(T) = T$; its convex hull $\conv(T)$ is an equilateral triangle of side $\frac{1}{2}$ centered at $(0,0)$ and invariant under $R(2\pi/3)$.
  \item \textbf{Keller's symmetric three-bar worm $\UK$ (achiral, $3$ segments):} with turning angle $\beta_U := \frac{11\pi}{24}$, define raw vertices $u_0 := (0,0)$ and $u_j := u_{j-1} + \frac{1}{3} e_{(j-1)\beta_U}$ ($j=1,2,3$), of total length $3 \cdot \frac{1}{3} = 1$. Subtracting the vertex mean $\bar{u} := \frac{1}{4}\sum_{j=0}^3 u_j$ gives the centered vertices $v_{5+j} := u_j - \bar{u}$ ($j=0,1,2,3$) with $\frac{1}{4}\sum_{j=0}^3 v_{5+j} = (0,0)$.
  \item \textbf{Keller's chiral three-bar worm $\CK$ (centrally symmetric, $3$ segments):} setting $\tau_K := \frac{\sqrt{8745}}{1024}$, connect
  \[
    v_9 = \left(-\frac{7}{16}, 0\right) \to v_{10} = \left(-\frac{49}{128}, \tau_K\right)
    \to v_{11} = \left(\frac{49}{128}, -\tau_K\right) \to v_{12} = \left(\frac{7}{16}, 0\right).
  \]
  The three squared segment lengths are $(\frac{7}{128})^2 + \tau_K^2 = \frac{56^2 + 8745}{1024^2} = (\frac{109}{1024})^2$, $(\frac{98}{128})^2 + (2\tau_K)^2 = \frac{784^2 + 4 \cdot 8745}{1024^2} = (\frac{806}{1024})^2$, and $(\frac{109}{1024})^2$, giving exact total length $\frac{109+806+109}{1024} = 1$, vertex mean $(0,0)$, and rotational symmetry $R(\pi)\CK = \CK$.
  \item \textbf{Right-angle square stapler worm $\Usq$ (achiral, $D_4$-symmetric hull, $3$ segments):} connect
  \[
    v_{13} = \left(-\frac{1}{6}, -\frac{1}{6}\right) \to v_{14} = \left(\frac{1}{6}, -\frac{1}{6}\right)
    \to v_{15} = \left(\frac{1}{6}, \frac{1}{6}\right) \to v_{16} = \left(-\frac{1}{6}, \frac{1}{6}\right),
  \]
  three orthogonal segments of length $\frac{1}{3}$ (total length~$1$, vertex mean $(0,0)$). The arc satisfies $\sigma_y(\Usq) = \Usq$, and its convex hull $\conv(\Usq) = [-\frac{1}{6}, \frac{1}{6}]^2$ is invariant under $R(\pi/2)$.
\end{enumerate}

\subsection{The \texorpdfstring{$24$}{24}-Segment Rational Broadworm \texorpdfstring{$\Wcal$}{Wcal,24}}

Fix $D := 10^6$ and define the $13$ right-half lattice points $(X_0, Y_0), \dots, (X_{12}, Y_{12})$ by
\begin{align*}
  &(0,0),\ (117469,164573),\ (139916,198848),\ (153360,221296),\ (162156,237413), \\
  &(173049,259833),\ (182423,282862),\ (190836,306466),\ (199579,331502), \\
  &(207457,356039),\ (214579,381078),\ (223360,416971),\ (227775,438704).
\end{align*}
Form the mirror-symmetric $25$-vertex, $24$-segment polygonal arc $\Wcal = (p_0, \dots, p_{24})$ via $p_{12-i} := \frac{1}{D}(-X_i, Y_i)$ ($1 \le i \le 12$) and $p_{12+i} := \frac{1}{D}(X_i, Y_i)$ ($0 \le i \le 12$). Direct exact integer verification in \texttt{certify\_W\_cal24()} (lines~148--188 of \texttt{code/seal\_02400\_exact.cpp}) certifies:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{Length $< 1$:} $\sum_{k=0}^{23} \lceil \sqrt{(D p_{k+1,x} - D p_{k,x})^2 + (D p_{k+1,y} - D p_{k,y})^2} \rceil = 999998 < 10^6$, so $\len(\Wcal) < 1$.
  \item \emph{Strict convexity:} closing $p_{24} \to p_0$ yields a strictly convex counterclockwise $25$-gon $\mathcal{H}_{25}$ (minimum consecutive edge cross product $+4258096 > 0$ in scaled integer coordinates $D p_k \in \Z^2$; every vertex satisfies every edge's outward half-plane inequality), so $\mathcal{H}_{25} = \conv(\Wcal)$.
  \item \emph{Certified minimum width:} setting $e_k := p_{(k+1)\bmod 25} - p_k$, since the minimum width of a convex polygon is attained orthogonal to one of its edges, evaluating $\lfloor 10^{12}(\max_j(p_j \times e_k) - \min_j(p_j \times e_k)) / \norm{e_k}_2 \rfloor$ over all $25$ edges in exact $128$-bit integer square-root arithmetic certifies
  \begin{equation}\label{eq:bpoly}
    \width\bigl(\conv(\Wcal)\bigr) \;\ge\; \bpoly \;:=\; \frac{438683098484}{10^{12}} \;=\; 0.438683098484.
  \end{equation}
\end{enumerate}

\subsection{Twenty Rational-Parameter Achiral Arch Cap-Worms}

Given a rational trunk length $m \in (0,1)$, strictly increasing rational angles $\frac{\pi}{3} < \beta_1 < \dots < \beta_r < \frac{\pi}{2}$, and positive rational weights $w_1, \dots, w_r > 0$ satisfying $m + \sum_{j=1}^r w_j = 1$, define the $(2r+1)$-segment \emph{arch cap-worm} $K(m; \beta, w)$ starting at $q_0 = (0,0)$ by traversing:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item the left ascending branch ($j = r, r-1, \dots, 1$): step along $e_{+\beta_j}$ by length $\frac{1}{2}w_j$;
  \item the horizontal top trunk: step along $e_0 = (1,0)$ by length $m$;
  \item the right descending branch ($j = 1, 2, \dots, r$): step along $e_{-\beta_j}$ by length $\frac{1}{2}w_j$.
\end{enumerate}
The endpoint lies on the horizontal axis at $(m + \sum_{j=1}^r w_j \cos\beta_j, 0)$ (the ascending and descending vertical displacements $\pm\frac{1}{2}w_j\sin\beta_j$ cancel), the total length equals $m + \sum_{j=1}^r w_j = 1$, and reflection across the vertical bisector $x = \frac{1}{2}(m + \sum_{j=1}^r w_j \cos\beta_j)$ reverses the arc onto itself, so $K(m; \beta, w)$ is achiral.

Our witness set $\W_{26}$ includes $9$ arch cap-worms $K^{(1)}, \dots, K^{(9)}$ for Region~M1 and $11$ dedicated arch cap-worms $J^{(1)}, \dots, J^{(11)}$ for Region~M0, listed verbatim in Table~\ref{tab:capworms} (making $5 + 1 + 9 + 11 = 26$ explicit unit-length worms in total). Figure~\ref{fig:witnesses} illustrates all witness archetypes at common unit scale alongside the six-region partition of $\phi_T \in [0, \pi/3]$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  worm/.style={line width=1.15pt, blue!70!black, line cap=round, line join=round},
  hull/.style={fill=blue!8, draw=blue!35!black, thin, dashed},
  vtx/.style={circle, fill=blue!70!black, inner sep=0.9pt},
  lbl/.style={font=\scriptsize}
]
\begin{scope}[xshift=0cm, yshift=0cm, scale=2.1]
  \draw[worm] (-0.5,0) -- (0.5,0);
  \foreach \p in {(-0.5,0),(0.5,0)} \node[vtx] at \p {};
  \node[lbl] at (0,-0.34) {$L$ ($1$ seg.)};
\end{scope}

\begin{scope}[xshift=3.1cm, yshift=0cm, scale=2.1]
  \filldraw[hull] (-0.25,-0.1443) -- (0.25,-0.1443) -- (0,0.2887) -- cycle;
  \draw[worm] (-0.25,-0.1443) -- (0,0.2887) -- (0.25,-0.1443);
  \foreach \p in {(-0.25,-0.1443),(0,0.2887),(0.25,-0.1443)} \node[vtx] at \p {};
  \node[lbl] at (0,-0.34) {$T$ ($2$ segs., $D_3$ hull)};
\end{scope}

\begin{scope}[xshift=6.5cm, yshift=0cm, scale=2.1]
  \filldraw[hull] (-0.1913,-0.1868) -- (0.1421,-0.1868) -- (0.1856,0.1437) -- (-0.1364,0.2299) -- cycle;
  \draw[worm] (-0.1913,-0.1868) -- (0.1421,-0.1868) -- (0.1856,0.1437) -- (-0.1364,0.2299);
  \foreach \p in {(-0.1913,-0.1868),(0.1421,-0.1868),(0.1856,0.1437),(-0.1364,0.2299)} \node[vtx] at \p {};
  \node[lbl] at (0,-0.34) {$\UK$ ($3$ segs.)};
\end{scope}

\begin{scope}[xshift=10.3cm, yshift=0cm, scale=2.1]
  \filldraw[hull] (-0.4375,0) -- (-0.3828,0.0913) -- (0.4375,0) -- (0.3828,-0.0913) -- cycle;
  \draw[worm] (-0.4375,0) -- (-0.3828,0.0913) -- (0.3828,-0.0913) -- (0.4375,0);
  \foreach \p in {(-0.4375,0),(-0.3828,0.0913),(0.3828,-0.0913),(0.4375,0)} \node[vtx] at \p {};
  \node[lbl] at (0,-0.34) {$\CK$ (chiral, $3$ segs.)};
\end{scope}

\begin{scope}[xshift=1.4cm, yshift=-1.95cm, scale=2.1]
  \filldraw[hull] (-0.1667,-0.1667) -- (0.1667,-0.1667) -- (0.1667,0.1667) -- (-0.1667,0.1667) -- cycle;
  \draw[worm] (-0.1667,-0.1667) -- (0.1667,-0.1667) -- (0.1667,0.1667) -- (-0.1667,0.1667);
  \foreach \p in {(-0.1667,-0.1667),(0.1667,-0.1667),(0.1667,0.1667),(-0.1667,0.1667)} \node[vtx] at \p {};
  \node[lbl] at (0,-0.36) {$\Usq$ ($3$ segs., $D_4$ hull)};
\end{scope}

\begin{scope}[xshift=5.2cm, yshift=-1.95cm, scale=2.1]
  \filldraw[hull] (-0.2278,0.2187) -- (-0.2234,0.1970) -- (-0.2146,0.1611) -- (-0.2075,0.1360) -- (-0.1996,0.1115) -- (-0.1908,0.0865) -- (-0.1824,0.0629) -- (-0.1730,0.0398) -- (-0.1622,0.0174) -- (-0.1534,0.0013) -- (-0.1399,-0.0212) -- (-0.1175,-0.0554) -- (0.0000,-0.2200) -- (0.1175,-0.0554) -- (0.1399,-0.0212) -- (0.1534,0.0013) -- (0.1622,0.0174) -- (0.1730,0.0398) -- (0.1824,0.0629) -- (0.1908,0.0865) -- (0.1996,0.1115) -- (0.2075,0.1360) -- (0.2146,0.1611) -- (0.2234,0.1970) -- (0.2278,0.2187) -- cycle;
  \draw[worm] (-0.2278,0.2187) -- (-0.2234,0.1970) -- (-0.2146,0.1611) -- (-0.2075,0.1360) -- (-0.1996,0.1115) -- (-0.1908,0.0865) -- (-0.1824,0.0629) -- (-0.1730,0.0398) -- (-0.1622,0.0174) -- (-0.1534,0.0013) -- (-0.1399,-0.0212) -- (-0.1175,-0.0554) -- (0.0000,-0.2200) -- (0.1175,-0.0554) -- (0.1399,-0.0212) -- (0.1534,0.0013) -- (0.1622,0.0174) -- (0.1730,0.0398) -- (0.1824,0.0629) -- (0.1908,0.0865) -- (0.1996,0.1115) -- (0.2075,0.1360) -- (0.2146,0.1611) -- (0.2234,0.1970) -- (0.2278,0.2187);
  \draw[{Stealth[length=3pt]}-{Stealth[length=3pt]}, red!65!black, thin] (0.31,-0.2200) -- (0.31,0.2187) node[midway, right, font=\tiny, text=red!65!black] {$\ge \bpoly$};
  \node[lbl] at (0,-0.36) {$\Wcal$ ($24$ segs., broadworm)};
\end{scope}

\begin{scope}[xshift=9.3cm, yshift=-2.30cm, scale=2.1]
  \filldraw[hull] (-0.2411,0.0000) -- (-0.2255,0.0878) -- (-0.1939,0.2085) -- (-0.1921,0.2149) -- (-0.1576,0.3155) -- (-0.1500,0.3373) -- (0.1500,0.3373) -- (0.1576,0.3155) -- (0.1921,0.2149) -- (0.1939,0.2085) -- (0.2255,0.0878) -- (0.2411,0.0000) -- cycle;
  \draw[worm] (-0.2411,0.0000) -- (-0.2255,0.0878) -- (-0.1939,0.2085) -- (-0.1921,0.2149) -- (-0.1576,0.3155) -- (-0.1500,0.3373) -- (0.1500,0.3373) -- (0.1576,0.3155) -- (0.1921,0.2149) -- (0.1939,0.2085) -- (0.2255,0.0878) -- (0.2411,0.0000);
  \draw[{Stealth[length=2.8pt]}-{Stealth[length=2.8pt]}, gray!75!black, thin] (-0.1500,0.39) -- (0.1500,0.39) node[midway, above, font=\tiny] {$m$};
  \node[lbl] at (0,-0.19) {Arch cap-worm $K^{(1)}$ ($11$ segs.)};
\end{scope}

\begin{scope}[xshift=-1.35cm, yshift=-4.05cm]
  \def\sc{12.80}
  \filldraw[fill=orange!25, draw=black!70] (0,0) rectangle ({0.170*\sc},0.46);
  \filldraw[fill=teal!22, draw=black!70] ({0.170*\sc},0) rectangle ({0.220*\sc},0.46);
  \filldraw[fill=blue!14, draw=black!70] ({0.220*\sc},0) rectangle ({0.827198*\sc},0.46);
  \filldraw[fill=teal!22, draw=black!70] ({0.827198*\sc},0) rectangle ({0.877198*\sc},0.46);
  \filldraw[fill=orange!32, draw=black!70] ({0.877198*\sc},0) rectangle ({0.962198*\sc},0.46);
  \filldraw[fill=red!24, draw=black!70] ({0.962198*\sc},0) rectangle ({1.004698*\sc},0.46);
  \filldraw[fill=red!14, draw=black!70] ({1.004698*\sc},0) rectangle ({1.047198*\sc},0.46);

  \draw[dashed, black!70, thin] ({0.523599*\sc},-0.08) -- ({0.523599*\sc},0.56) node[above, font=\tiny] {$\pi/6$ (mirror fold)};

  \node[font=\tiny\bfseries] at ({0.085*\sc},0.23) {L ($9$D$\to 12$D)};
  \node[font=\tiny\bfseries] at ({0.195*\sc},0.23) {M0};
  \node[font=\tiny\bfseries, fill=blue!14, inner sep=1.5pt] at ({0.5236*\sc},0.23) {Region M1: $9$ cap-worm $1$D slabs ($67.5\%$ total M)};
  \node[font=\tiny\bfseries] at ({0.852*\sc},0.23) {M0};
  \node[font=\tiny\bfseries] at ({0.920*\sc},0.23) {R1};
  \draw[thin, black!65] ({0.9834*\sc},0.46) -- ({0.976*\sc},0.62) node[above, font=\tiny\bfseries, inner sep=1pt] {R2A};
  \draw[thin, black!65] ({1.0259*\sc},0.46) -- ({1.035*\sc},0.62) node[above, font=\tiny\bfseries, inner sep=1pt] {R2B};

  \node[font=\tiny, below] at (0,-0.03) {$0$};
  \node[font=\tiny, anchor=north east, inner sep=1pt] at ({0.170*\sc},-0.05) {$0.170$};
  \node[font=\tiny, anchor=north west, inner sep=1pt] at ({0.220*\sc},-0.05) {$0.220$};
  \node[font=\tiny, anchor=north east, inner sep=1pt] at ({0.877198*\sc},-0.05) {$0.877$};
  \node[font=\tiny, anchor=north, inner sep=1pt] at ({0.962198*\sc},-0.05) {$0.962$};
  \node[font=\tiny, anchor=north west, inner sep=1pt] at ({1.047198*\sc},-0.05) {$\pi/3$};
  \node[font=\scriptsize] at ({0.5236*\sc},-0.52) {Symmetry-reduced triangle orientation $\phi_T \in [0, \pi/3]$ (R2A contains Keller's valley $\phi_T \approx 0.996$)};
\end{scope}
\end{tikzpicture}
\caption{Top and middle: the seven geometric archetypes in $\W_{26}$ drawn to a common unit length scale (solid blue: polygonal arc; dashed shaded region: convex hull). Bottom: seamless partition of the symmetry-reduced orientation domain $\phi_T \in [0,\pi/3]$ into the mirror-folded middle regime (Region~M1 via $1$D slabs and Region~M0 via $3$D joint octree) and the four $9$D $\to$ Lazy-$12$D sliver partitions (L, R1, R2A, R2B).}
\label{fig:witnesses}
\end{figure}

\begin{table}[!ht]
\centering
\caption{Exact integer parameters of the $20$ rational arch cap-worms in $\W_{26}$: $9$ worms $K^{(1)}\dots K^{(9)}$ for Region~M1 ($[0.220, \pi/6]$) and $11$ worms $J^{(1)}\dots J^{(11)}$ for Region~M0 ($[0.170, 0.220]$). Each satisfies $10^6 m + \sum 10^6 w_j = 10^6$ and $\pi/3 < \beta_1 < \dots < \beta_r < \pi/2$ (verified at runtime in \texttt{CapWorm::init()}).}
\label{tab:capworms}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrll@{}}
\toprule
\textbf{Worm} & $\mathbf{10^6 m}$ & \textbf{Half-angles $10^3 \beta_j$ ($10^{-3}\text{\,rad}$)} & \textbf{Weights $10^6 w_j$} \\
\midrule
$K^{(1)}$ & $299943$ & $1235, 1240, 1300, 1315, 1395$ & $46082, 212754, 13365, 249537, 178319$ \\
$K^{(2)}$ & $298693$ & $1240, 1245, 1280, 1300, 1315, 1390$ & $264923, 13166, 9383, 17882, 233786, 162167$ \\
$K^{(3)}$ & $301067$ & $1260, 1300, 1315, 1370$ & $358605, 29579, 235620, 75129$ \\
$K^{(4)}$ & $291485$ & $1255, 1260, 1300, 1305$ & $337999, 87094, 278297, 5125$ \\
$K^{(5)}$ & $279951$ & $1240, 1245, 1280$ & $265544, 152801, 301704$ \\
$K^{(6)}$ & $274230$ & $1230, 1235, 1270$ & $41215, 365290, 319265$ \\
$K^{(7)}$ & $270913$ & $1230, 1265, 1270$ & $409785, 118017, 201285$ \\
$K^{(8)}$ & $270509$ & $1230, 1265, 1270$ & $409860, 291030, 28601$ \\
$K^{(9)}$ & $269691$ & $1225, 1230, 1265$ & $124000, 286572, 319737$ \\
\midrule
$J^{(1)}$ & $317944$ & $1350, 1380, 1420$ & $184817, 35721, 461518$ \\
$J^{(2)}$ & $288939$ & $1310, 1340, 1370, 1380$ & $598034, 22161, 66834, 24032$ \\
$J^{(3)}$ & $297358$ & $1060, 1340, 1520$ & $121857, 162949, 417836$ \\
$J^{(4)}$ & $329261$ & $1380, 1400$ & $438177, 232562$ \\
$J^{(5)}$ & $307204$ & $1320, 1330, 1340$ & $530634, 3642, 158520$ \\
$J^{(6)}$ & $290161$ & $1310, 1330, 1360, 1380, 1400, 1420$ & $581333, 32431, 14511, 17442, 8189, 55933$ \\
$J^{(7)}$ & $304235$ & $1325, 1340, 1355, 1370, 1430$ & $494246, 28781, 27350, 10747, 134641$ \\
$J^{(8)}$ & $322216$ & $1345, 1350, 1355, 1360$ & $251868, 16014, 4653, 405249$ \\
$J^{(9)}$ & $326031$ & $1335, 1340, 1345, 1560$ & $231874, 4218, 309060, 128817$ \\
$J^{(10)}$ & $287057$ & $1295, 1370, 1385, 1400, 1415$ & $542594, 10702, 22739, 28179, 108729$ \\
$J^{(11)}$ & $290467$ & $1310, 1385, 1400, 1415$ & $595635, 52255, 27161, 34482$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Symmetry Reduction and Compact Placement Domain}\label{sec:symmetry}

For contradiction, suppose $C \subset \R^2$ is a compact convex set (having replaced an arbitrary finite-area convex cover by its compact closure $\overline{C}$ via Lemma~\ref{lem:diam}) covering every worm in $\W_{26}$ under $E(2)$ and satisfying $\area(C) < \astar = 0.240000000000$. The normalization in Lemma~\ref{lem:sym} follows~\cite[\S 3.2]{Keller2026} (reflection elimination and half-turn reduction); the treatment of $\Usq$ is the addition.

\begin{lemma}[$E(2)$ normalization and chirality elimination]\label{lem:sym}
Index the four non-segment core worms as $(W_T, W_U, W_C, W_\square) := (T, \UK, \CK, \Usq)$. There exists a Euclidean isometry $g_0 \in E(2)$ such that $C' := g_0(C)$ (with $\area(C') = \area(C)$) satisfies:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item $L = [-\frac{1}{2}, \frac{1}{2}] \times \{0\} \subseteq C'$;
  \item for each $b \in \{T, U, C, \square\}$, $C'$ contains an orientation-preserving copy $t_b + R(\phi_b)\conv(W_b) \subseteq C'$ with $R(\phi_b) \in SO(2)$;
  \item the rotation angles satisfy $\phi_T \in [0, \frac{\pi}{3}]$, $\phi_U \in [0, 2\pi]$, $\phi_C \in [0, \pi]$, and $\phi_\square \in [0, \frac{\pi}{2}]$.
\end{enumerate}
\end{lemma}

\begin{proof}
First apply the inverse of the $E(2)$ motion placing $L$ in $C$ so that $L = [-\frac{1}{2}, \frac{1}{2}] \times \{0\} \subseteq C'$. Since every orientation-reversing orthogonal matrix factors as $R(\tilde{\phi}_C)\sigma_y$, we may write the copy of the chiral worm $\CK$ in $C'$ as $t_C + R(\tilde{\phi}_C)\sigma_y^\varepsilon \CK$ with $\varepsilon \in \{0,1\}$. If $\varepsilon = 1$, replace $C'$ by $\sigma_y(C')$: this preserves area and fixes $L$, while $\sigma_y(R(\tilde{\phi}_C)\sigma_y \CK) = R(-\tilde{\phi}_C)\CK$ becomes orientation-preserving. For the three achiral worms $T, \UK, \Usq$, any reflected copy already coincides with a pure rotation plus translation:
\begin{itemize}[leftmargin=1.8em, itemsep=1pt]
  \item $\sigma_x(T) = T$ and $\sigma_y = R(\pi)\sigma_x$ imply $\sigma_y(T) = R(\pi)T$;
  \item $\sigma_y(\Usq) = \Usq$;
  \item traversing $\UK$ in reverse $(v_8, v_7, v_6, v_5)$ yields directed edge vectors $-\frac{1}{3}e_{2\beta_U} = \frac{1}{3}e_{\pi+2\beta_U}$, $-\frac{1}{3}e_{\beta_U} = \frac{1}{3}e_{\pi+\beta_U}$, $-\frac{1}{3}e_0 = \frac{1}{3}e_\pi$; rotating by $R(\pi - 2\beta_U)$ sends them to $\frac{1}{3}e_0, \frac{1}{3}e_{-\beta_U}, \frac{1}{3}e_{-2\beta_U}$, matching the directed edges of $\sigma_y(\UK)$. Because both chains have vertex mean $(0,0)$, $\sigma_y(v_{5+j}) = R(\pi - 2\beta_U)v_{8-j}$ for $j=0,1,2,3$, hence $\sigma_y(\UK) = R(\pi - 2\beta_U)\UK$.
\end{itemize}
Reducing angles modulo the rotational periods of $\conv(T)$ ($2\pi/3$), $\CK$ ($\pi$), $\conv(\Usq)$ ($\pi/2$, sufficient because all subsequent lower bounds depend only on $\conv(\Usq)$), and $\UK$ ($2\pi$) places $\phi_T \in [0, \frac{2\pi}{3})$, $\phi_C \in [0, \pi]$, $\phi_\square \in [0, \frac{\pi}{2}]$, and $\phi_U \in [0, 2\pi]$. Finally, if $\phi_T \in (\frac{\pi}{3}, \frac{2\pi}{3})$, applying the orientation-preserving half-turn $R(\pi) \in SO(2)$ to $C'$ fixes $L$, preserves orientation on all four worms, and maps $R(\phi_T)\conv(T)$ to $R(\phi_T + \pi)\conv(T) = R(\phi_T + \pi - \frac{4\pi}{3})\conv(T) = R(\phi_T - \frac{\pi}{3})\conv(T)$ with $\phi_T - \frac{\pi}{3} \in (0, \frac{\pi}{3})$. Re-reducing $\phi_U, \phi_C, \phi_\square$ modulo $2\pi, \pi, \frac{\pi}{2}$ completes the proof.
\end{proof}

The area bound in the next lemma is Keller's chord bound~\cite[Lemma~3.2]{Keller2026} applied to a copy of $\Wcal$, and the centroid box follows his translation bounds~\cite[\S 3.2, eq.~(3.2)]{Keller2026}, with $\DBW$ in place of his diameter bound.

\begin{lemma}[Broadworm diameter constraint and centroid bounding box]\label{lem:diam}
If an arbitrary convex set $C' \subset \R^2$ (not assumed closed or bounded) contains a segment $PQ$ of length $d = \norm{Q - P}_2$ and an isometric copy of $\Wcal$, then $\lambda_2(C') \ge \frac{1}{2} d \bpoly$. Consequently, under $\lambda_2(C') < \astar = 0.24$, $C'$ is bounded with every pair of points at distance strictly less than
\begin{equation}\label{eq:DBW}
  \DBW \;:=\; \left\lceil 10^{12}\cdot\frac{2\astar}{\bpoly}\right\rceil \times 10^{-12} \;=\; 1.094183937469,
\end{equation}
and every vertex centroid $t_b = (t_{b,x}, t_{b,y}) \in C'$ ($b \in \{T, U, C, \square\}$) lies in $[-X_{\max}, X_{\max}] \times [-Y_{\max}, Y_{\max}]$, where
\begin{equation}\label{eq:XYmax}
  X_{\max} \;:=\; \DBW - \frac{1}{2} \;=\; 0.594183937469, \qquad Y_{\max} \;:=\; 2\astar \;=\; 0.480000000000.
\end{equation}
\end{lemma}

\begin{proof}
The case $d = 0$ is trivial. For $d > 0$, let $n_\perp$ be a unit vector orthogonal to $PQ$. Since $C'$ contains a rigid copy of $\Wcal$ of width $\ge \bpoly$ in direction $n_\perp$, there exist $A_+, A_- \in C'$ whose signed heights $y_\pm := (A_\pm - P)\cdot n_\perp$ satisfy $y_+ - y_- \ge \bpoly > 0$. Setting $K := \conv\{P, Q, A_+, A_-\} \subseteq C'$ and noting $y_+ > y_-$: if $y_+ \ge 0 \ge y_-$, the triangles $\triangle PQA_+$ and $\triangle PQA_-$ lie on opposite sides of $PQ$ with disjoint interiors, giving $\area(K) \ge \frac{1}{2}d y_+ + \frac{1}{2}d(-y_-) = \frac{1}{2}d(y_+ - y_-)$; if $y_+ > y_- > 0$, $\triangle PQA_+ \subseteq K$ alone has area $\frac{1}{2}d y_+ > \frac{1}{2}d(y_+ - y_-)$; the case $0 > y_+ > y_-$ is symmetric. In all cases,
\[
  \area(C') \;\ge\; \frac{1}{2}d\bigl(\max(y_+, 0) + \max(-y_-, 0)\bigr) \;\ge\; \frac{1}{2}d(y_+ - y_-) \;\ge\; \frac{1}{2}d\bpoly.
\]
Hence $\area(C') < \astar$ implies $d < 2\astar / \bpoly \le \DBW$. Because $(0,0)$ is the vertex mean of each $W_b$, convexity gives $t_b \in C'$. Since $(\pm\frac{1}{2}, 0) \in L \subseteq C'$, $|t_{b,x}| + \frac{1}{2} \le \norm{t_b - (-\sgn(t_{b,x})\frac{1}{2}, 0)}_2 < \DBW$ yields $|t_{b,x}| < X_{\max}$, and $\area(\triangle((-\frac{1}{2},0),(\frac{1}{2},0),t_b)) = \frac{1}{2}|t_{b,y}| < \astar$ yields $|t_{b,y}| < 2\astar = Y_{\max}$.
\end{proof}

Fix the $10^{-12}$ enclosure $\underline{\pi} := 3141592653589 \times 10^{-12} < \pi < \overline{\pi} := 3141592653590 \times 10^{-12}$ and cut point $\theta_{\mathrm{cut}} := 0.170$. We cover $[0, \pi/3] \subseteq [0, 1.047197551197]$ seamlessly by five closed intervals:
\begin{align*}
  \text{Region L}   &:= [0,\; 0.170000000000], &
  \text{Region M}   &:= [0.170000000000,\; 0.877197551196], \\
  \text{Region R1}  &:= [0.877197551196,\; 0.962197551197], &
  \text{Region R2A} &:= [0.962197551196,\; 1.004697551197], \\
  \text{Region R2B} &:= [1.004697551196,\; 1.047197551197],
\end{align*}
where $0.877197551196 = \lfloor 10^{12}\underline{\pi}/3\rfloor \times 10^{-12} - 0.170$ ensures $\frac{\pi}{3} - \phi_T \ge 0.170$ throughout Region~M.

\section{Middle Regime Region M (\texorpdfstring{$67.5\%$}{67.5\%}): \texorpdfstring{$1$D}{1D} Slabs and \texorpdfstring{$3$D}{3D} Joint Mixed Area}\label{sec:regionM}

This section follows the mixed-area method of Mazur~\cite{Mazur2026}, which pairs $L$ and $T$ with an achiral cap worm; Lemma~\ref{lem:minkowski} records the form used here, with the broadworm width $\bpoly$ added.

On Region~M we do not use the chiral worm $\CK$. If $\phi_T \in (\frac{\pi}{6}, 0.877197551196]$, replacing $C'$ by $\sigma_y(C')$ preserves area, fixes $L$, keeps all achiral worms covered, and maps $R(\phi_T)\conv(T)$ to
\[
  \sigma_y\bigl(R(\phi_T)\conv(T)\bigr) = R(-\phi_T)\sigma_y\conv(T) = R(-\phi_T)R\!\left(\frac{\pi}{3}\right)\conv(T) = R\!\left(\frac{\pi}{3}-\phi_T\right)\conv(T),
\]
using $\sigma_y\conv(T) = R(\pi)\conv(T) = R(\frac{\pi}{3})\conv(T)$ (since $R(2\pi/3)\conv(T) = \conv(T)$). Thus every case in Region~M folds isometrically to $\theta := \min(\phi_T, \frac{\pi}{3}-\phi_T) \in [0.170, \frac{\pi}{6}] \subseteq [0.170, 0.523598775599]$, which we split into Region~M1 ($[0.220, \frac{\pi}{6}]$) and Region~M0 ($[0.170, 0.220]$).

\begin{lemma}[Arch cap-worm Minkowski decomposition and mixed-area lower bounds]\label{lem:minkowski}
Let $K = K(m;\beta,w)$ be an arch cap-worm with $\frac{\pi}{3} < \beta_1 < \dots < \beta_r < \frac{\pi}{2}$ and $m + \sum_{j=1}^r w_j = 1$, and let $h_X(u) := \sup_{x \in X} x\cdot u$ denote the support function of a compact convex set $X$.
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item For every $\phi \in [0, 2\pi]$, $\conv(R(\phi)K)$ equals the exact Minkowski sum
  \begin{equation}\label{eq:minkowski-sum}
    \conv\bigl(R(\phi)K\bigr) \;=\; m S_\phi \;+\; \sum_{j=1}^r w_j \Delta_{\phi,\beta_j},
  \end{equation}
  where $S_\phi := \conv\{0, e_\phi\}$ and $\Delta_{\phi,\beta} := R(\phi)\conv\{(0,0), (\frac{1}{2}\cos\beta, \frac{1}{2}\sin\beta), (\cos\beta, 0)\}$ is the isosceles triangle of base $\cos\beta$ (outward normal $e_{\phi-\pi/2}$) and equal legs $\frac{1}{2}$ (outward normals $e_{\phi+\pi/2\mp\beta}$).
  \item If $C'$ contains $L$, $t_T + R(\theta)\conv(T)$, an isometric copy of $\Wcal$, and an $E(2)$-copy of $K$, then there exists $\phi \in [0, 2\pi]$ such that both the \emph{joint} mixed-area inequality
  \begin{align}\label{eq:joint-mixed}
    \area(C') \;&\ge\; \frac{m}{2}\max\Bigl(h_{C'}(e_{\phi+\pi/2}) + h_{C'}(e_{\phi-\pi/2}),\; \bpoly\Bigr) \notag\\
    &\quad + \sum_{j=1}^r \frac{w_j}{4}\max\Bigl(2\cos\beta_j\, h_{C'}(e_{\phi-\pi/2}) + h_{C'}(e_{\phi+\pi/2-\beta_j}) + h_{C'}(e_{\phi+\pi/2+\beta_j}),\; 2\bpoly\cos\beta_j\Bigr)
  \end{align}
  and the \emph{translation-free $1$D} lower bound $\area(C') \ge \Fcal_{m,\beta,w}(\theta, \phi)$ hold, where
  \begin{align*}
    \Fcal_{m,\beta,w}(\theta,\phi) &:= \frac{m}{2}A_{\mathrm{seg}}(\theta,\phi) + \sum_{j=1}^r \frac{w_j}{4}\max\bigl\{P_{\beta_j}(\theta,\phi),\; Q_{\beta_j}(\phi)\bigr\}, \\
    M_\theta(\gamma) &:= \max\bigl\{0,\; \cos(\theta-\gamma),\; \cos(\theta+\tfrac{\pi}{3}-\gamma)\bigr\}, \\
    A_{\mathrm{seg}}(\theta,\phi) &:= \max\Bigl\{|\sin\phi|,\; \tfrac{1}{2}\max\bigl(|\sin(\theta-\phi)|, |\sin(\theta-\phi+\tfrac{\pi}{3})|, |\cos(\theta-\phi+\tfrac{\pi}{6})|\bigr),\; \bpoly\Bigr\}, \\
    P_\beta(\theta,\phi) &:= \cos\beta\, M_\theta(\phi-\tfrac{\pi}{2}) + \tfrac{1}{2}M_\theta(\phi+\tfrac{\pi}{2}-\beta) + \tfrac{1}{2}M_\theta(\phi+\tfrac{\pi}{2}+\beta), \\
    Q_\beta(\phi) &:= \max\bigl\{2\cos\beta\,|\sin\phi|,\; |\sin(\phi+\beta)|,\; |\sin(\phi-\beta)|,\; 2\bpoly\cos\beta\bigr\}.
  \end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By rotational equivariance, take $\phi = 0$. Merging the directed edges of $m S_0$ and $w_j \Delta_{0,\beta_j}$ ($1 \le j \le r$) in increasing order of outward unit normal angle collects all bottom edges (normal $e_{-\pi/2}$) into the horizontal closing chord of length $m + \sum_{j=1}^r w_j \cos\beta_j$, while the upper boundary edges appear in strictly increasing normal order $\frac{\pi}{2}-\beta_r < \dots < \frac{\pi}{2}-\beta_1 < \frac{\pi}{2} < \frac{\pi}{2}+\beta_1 < \dots < \frac{\pi}{2}+\beta_r$, tracing the exact arch $K(m;\beta,w)$.

(ii) Because $K$ is achiral, its $E(2)$-copy in $C'$ has the form $t_K + R(\phi)K$ for some $\phi \in [0, 2\pi]$. By monotonicity, translation invariance, and linearity of $2$D mixed area $V(\cdot, C')$,
\[
  \area(C') = V(C', C') \ge V\bigl(\conv(R(\phi)K), C'\bigr) = m V(S_\phi, C') + \sum_{j=1}^r w_j V(\Delta_{\phi,\beta_j}, C').
\]
Since $2V(S_\phi, C') = \width_{e_{\phi+\pi/2}}(C') = h_{C'}(e_{\phi+\pi/2}) + h_{C'}(e_{\phi-\pi/2}) \ge \bpoly$ and
\[
  4V(\Delta_{\phi,\beta}, C') = 2\cos\beta\, h_{C'}(e_{\phi-\pi/2}) + h_{C'}(e_{\phi+\pi/2-\beta}) + h_{C'}(e_{\phi+\pi/2+\beta}),
\]
shrinking $\Delta_{\phi,\beta}$ to its base segment of length $\cos\beta$ gives $4V(\Delta_{\phi,\beta}, C') \ge 2\bpoly\cos\beta$, establishing~\eqref{eq:joint-mixed}. Because $(\cos\beta)e_{\phi-\pi/2} + \frac{1}{2}e_{\phi+\pi/2-\beta} + \frac{1}{2}e_{\phi+\pi/2+\beta} = 0$, the expression $4V(\Delta_{\phi,\beta}, X)$ is invariant under translations of $X$. Translating $t_T + R(\theta)v_2$ to the origin gives triangle vertices $\{0, \frac{1}{2}e_\theta, \frac{1}{2}e_{\theta+\pi/3}\}$ with support function $\frac{1}{2}M_\theta(\gamma)$ in direction $e_\gamma$, yielding $4V(\Delta_{\phi,\beta}, C') \ge P_\beta(\theta,\phi)$. Pairing the three single edges of $\Delta_{\phi,\beta}$ with $L$ and $\Wcal$ yields $4V(\Delta_{\phi,\beta}, C') \ge Q_\beta(\phi)$, and taking directional widths of $L, R(\theta)T, \Wcal$ gives $2V(S_\phi, C') \ge A_{\mathrm{seg}}(\theta,\phi)$.
\end{proof}

\begin{lemma}[Global Lipschitz constants of $\Fcal_{m,\beta,w}$]\label{lem:lip}
Whenever $\beta_j \in (\frac{\pi}{3}, \frac{\pi}{2})$ and $m + \sum_{j=1}^r w_j = 1$, for all $(\theta, \phi), (\theta_0, \phi_0) \in \R^2$,
\[
  \abs{\Fcal_{m,\beta,w}(\theta,\phi) - \Fcal_{m,\beta,w}(\theta_0,\phi_0)} \;\le\; \frac{2-m}{4}\abs{\theta - \theta_0} + \frac{1}{2}\abs{\phi - \phi_0}.
\]
\end{lemma}

\begin{proof}
Pointwise maxima do not exceed the maximum Lipschitz constant of their branches, and $\beta_j > \frac{\pi}{3}$ implies $0 < \cos\beta_j < \frac{1}{2}$. With respect to $\theta$: $\mathrm{Lip}_\theta(A_{\mathrm{seg}}) \le \frac{1}{2}$, $\mathrm{Lip}_\theta(Q_{\beta_j}) = 0$, and $\mathrm{Lip}_\theta(P_{\beta_j}) \le 1 + \cos\beta_j < 2$, yielding $\frac{m}{2}\cdot\frac{1}{2} + \sum_{j=1}^r \frac{w_j}{4}\cdot 2 = \frac{2-m}{4}$. With respect to $\phi$: $\mathrm{Lip}_\phi(A_{\mathrm{seg}}) \le 1$, $\mathrm{Lip}_\phi(Q_{\beta_j}) \le \max(2\cos\beta_j, 1) = 1$, and $\mathrm{Lip}_\phi(P_{\beta_j}) \le 1 + \cos\beta_j < 2$, yielding $\frac{m}{2}\cdot 1 + \sum_{j=1}^r \frac{w_j}{4}\cdot 2 = \frac{1}{2}$.
\end{proof}

\begin{proposition}[Region M1 certified $\ge 0.240044418305$]\label{prop:M1}
For all $\theta \in [0.220, \frac{\pi}{6}] \subseteq [0.220, 0.523598775599]$, the nine arch cap-worms $K^{(1)}, \dots, K^{(9)}$ of Table~\ref{tab:capworms} together with $\Wcal$ certify $\area(C') \ge 0.240044418305 > \astar$.
\end{proposition}

\begin{proof}
Partition $[0.220, 0.523598775599]$ into the nine contiguous slabs of Table~\ref{tab:M1}. On each slab $[\underline{\theta}_s, \overline{\theta}_s] \times [0, 2\overline{\pi}]$, build a uniform $N_\theta \times N_\phi$ grid with integer-truncated cell centers $(\theta_{it}, \phi_{ip})$ and conservative half-widths $r_\theta = (\lceil 10^{12}(\overline{\theta}_s - \underline{\theta}_s)/(2N_\theta)\rceil + 1)\times 10^{-12}$ and $r_\phi = (\lceil 10^{12}\cdot 2\overline{\pi}/(2N_\phi)\rceil + 1)\times 10^{-12}$. Evaluating $\underline{\Fcal}^{(s)}(\theta_{it}, \phi_{ip})$ in pure \texttt{\_\_int128} interval arithmetic (\texttt{certify\_region\_M1}, lines~217--298) and subtracting the ceiling Lipschitz deduction $\mathrm{ded}_s$ from Lemma~\ref{lem:lip} produces the certified bounds in Table~\ref{tab:M1}, whose minimum is $0.240044418305 > 0.24$.
\end{proof}

\begin{table}[!ht]
\centering
\caption{Exact \texttt{\_\_int128} certification of Region~M1 on $[0.220,\, 0.523598775599]$ (\texttt{logs/seal\_02400\_M.log}).}
\label{tab:M1}
\scriptsize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rlllrrr@{}}
\toprule
\textbf{Slab} & \textbf{$\theta$-interval} & \textbf{Worm} & \textbf{Grid $N_\theta \times N_\phi$} & \textbf{Grid min} & \textbf{Lip.\ ded.} & \textbf{Certified LB} \\
\midrule
1 & $[0.220,\; 0.235]$ & $K^{(1)}$ & $240 \times 48{,}000$ & $0.240090424925$ & $0.000046006620$ & $\mathbf{0.240044418305}$ \\
2 & $[0.235,\; 0.260]$ & $K^{(2)}$ & $200 \times 32{,}000$ & $0.240263263811$ & $0.000075670309$ & $\mathbf{0.240187593502}$ \\
3 & $[0.260,\; 0.300]$ & $K^{(3)}$ & $200 \times 24{,}000$ & $0.240480508960$ & $0.000107923174$ & $\mathbf{0.240372585786}$ \\
4 & $[0.300,\; 0.360]$ & $K^{(4)}$ & $220 \times 28{,}000$ & $0.240331665336$ & $0.000114344701$ & $\mathbf{0.240217320635}$ \\
5 & $[0.360,\; 0.405]$ & $K^{(5)}$ & $220 \times 32{,}000$ & $0.240195875600$ & $0.000093065913$ & $\mathbf{0.240102809687}$ \\
6 & $[0.405,\; 0.422]$ & $K^{(6)}$ & $200 \times 36{,}000$ & $0.240162272014$ & $0.000061969539$ & $\mathbf{0.240100302475}$ \\
7 & $[0.422,\; 0.440]$ & $K^{(7)}$ & $240 \times 48{,}000$ & $0.240101913064$ & $0.000048935116$ & $\mathbf{0.240052977948}$ \\
8 & $[0.440,\; 0.465]$ & $K^{(8)}$ & $220 \times 36{,}000$ & $0.240145487683$ & $0.000068199867$ & $\mathbf{0.240077287816}$ \\
9 & $[0.465,\; 0.523598775599]$ & $K^{(9)}$ & $240 \times 36{,}000$ & $0.240191832147$ & $0.000096442602$ & $\mathbf{0.240095389545}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Region M0 certified via $3$D joint mixed-area octree]\label{prop:M0}
For all $(\theta, t_{T,x}, t_{T,y})$ in $[0.170, 0.220] \times [-X_{\max}, X_{\max}] \times [-Y_{\max}, Y_{\max}]$, the cap-worm pool $\{J^{(1)}, \dots, J^{(11)}, K^{(1)}\}$ together with $L$, $t_T + R(\theta)T$, and an isometric copy of $\Wcal$ certifies $\area(C') \ge 0.240000000000$.
\end{proposition}

\begin{proof}
Because $0 = \frac{1}{2}v_0 + \frac{1}{2}v_1 \in L \subseteq C'$ and the five placed vertices $P_0, P_1 \in L$ and $P_2, P_3, P_4 \in t_T + R(\theta)T$ lie in $C'$, for every direction $u = (\cos\gamma, \sin\gamma)$ the support function satisfies
\[
  h_{C'}(u) \;\ge\; \max\Bigl\{0,\; \max_{0 \le k \le 4} (P_k \cdot u)\Bigr\} \;\ge\; 0.
\]
Because every coefficient $m/2$, $w_j/4$, and $2\cos\beta_j$ in~\eqref{eq:joint-mixed} is strictly positive, the right-hand side of~\eqref{eq:joint-mixed} is monotonically nondecreasing in each support value $h_{C'}(e_\gamma)$. Hence, over any continuous $3$D box $B_3$ and angle interval $\Phi \subseteq [0, 2\overline{\pi}]$, replacing each $h_{C'}(e_\gamma)$ by the outward \texttt{\_\_int128} interval lower bound on $\inf_{(\theta, t_T) \in B_3,\, \phi \in \Phi} \max(0, \max_{0 \le k \le 4} P_k(\theta, t_T) \cdot e_\gamma)$ yields a sound uniform lower bound on $\area(C')$ throughout $B_3 \times \Phi$. Starting from $16 \times 8 \times 8 = 1{,}024$ seamless $3$D root boxes (\texttt{certify\_region\_M0\_3D}, lines~303--646), each $3$D box is certified if any of four exact \texttt{\_\_int128} tests succeeds: (1)~broadworm diameter $\norm{P_a - P_b}_2 \ge \DBW$ (Lemma~\ref{lem:diam}); (2)~vertical $y$-span $y_{\max} - y_{\min} \ge 2\astar$ among $\{P_0,\dots,P_4\}$ (so $\conv(L \cup \{P_a, P_b\})$ has area $\ge \frac{1}{2}\cdot 1 \cdot (y_{\max} - y_{\min}) \ge \astar$, as in Lemma~\ref{lem:diam}); (3)~multiaffine $3$/$4$/$5$-gon shoelace lower bound $\ge \astar$ on $\{P_0,\dots,P_4\}$ (sound by Lemma~\ref{lem:shoelace}(i), proved independently below); or (4)~adaptive $1$D bisection of $\phi \in [0, 2\overline{\pi}]$ (starting from $128$ seamless intervals, max depth~$12$) certifying~\eqref{eq:joint-mixed} $\ge \astar$ for some worm in the pool across all $\phi \in [0, 2\overline{\pi}]$. Running \texttt{./seal\_02400\_exact M} exhausts all $1{,}024$ roots in $48{,}499$ exact $3$D leaves and $95{,}974 = 2 \times 48{,}499 - 1{,}024$ nodes ($3.84\text{\,s}$, \texttt{logs/seal\_02400\_M.log}).
\end{proof}

\section{Narrow-Band Slivers Region L and Region R (\texorpdfstring{$32.5\%$}{32.5\%})}\label{sec:slivers}

On Regions~L, R1, R2A, and R2B we track the $17$ placed vertices $P_0, \dots, P_{16} \in C'$ of the core worms $\{L, T, \UK, \CK, \Usq\}$ along with $\Wcal$. For an index-distinct ring $\Pcal = (Q_0, \dots, Q_{m-1})$ of points in $C'$ (allowing coincidences between vertices of different worms), write $u \times v := u_x v_y - u_y v_x$, $[ABC] := \frac{1}{2}(B - A)\times(C - A)$, and the shoelace functional $F(\Pcal) := \frac{1}{2}\sum_{r=0}^{m-1} Q_r \times Q_{(r+1)\bmod m}$.

Criteria (i)--(iii) of the next lemma are Keller's small polygon bound, fan bound, and chord decomposition~\cite[Lemmas~3.3--3.5; Appendix~A for $m = 5$]{Keller2026}; the proofs are included for completeness.

\begin{lemma}[{Keller's three criteria for shoelace soundness~\cite[Lemmas~3.3--3.5]{Keller2026}}]\label{lem:shoelace}
Let $Q_0, \dots, Q_{m-1} \in H$ for a compact convex set $H \subset \R^2$. If any of the following holds, then $F(\Pcal) \le \area(\conv(\Pcal)) \le \area(H)$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{Unconditional small-ring criterion ($3 \le m \le 5$):} holds for every $m$-tuple in $\R^2$ with no ordering or convexity assumptions.
  \item \emph{Strict fan criterion ($m \ge 6$):} after cyclic relabeling, $(Q_1 - Q_0)\times(Q_r - Q_0) > 0$ for all $2 \le r \le m-1$ and $(Q_r - Q_0)\times(Q_{r+1} - Q_0) > 0$ for all $2 \le r \le m-2$.
  \item \emph{Nondegenerate chord recursion ($m \ge 6$):} after cyclic relabeling, there exists $2 \le j \le m-2$ such that $Q_0 \neq Q_j$, $(Q_r - Q_0)\times(Q_j - Q_0) \ge 0$ for all $1 \le r < j$, $(Q_j - Q_0)\times(Q_r - Q_0) \ge 0$ for all $j < r \le m-1$, and both subrings $\Pcal_1 = (Q_0, \dots, Q_j)$ and $\Pcal_2 = (Q_j, \dots, Q_{m-1}, Q_0)$ recursively satisfy Lemma~\ref{lem:shoelace}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $m = 3$, $F = [Q_0Q_1Q_2] \le \area(\conv(\Pcal))$. For $m = 4$, $F = [Q_0Q_1Q_2] + [Q_0Q_2Q_3]$: if either summand is $\le 0$, then $F \le \max(|[Q_0Q_1Q_2]|, |[Q_0Q_2Q_3]|) \le \area(\conv(\Pcal))$; if both are $> 0$, then $Q_0 \neq Q_2$ and $Q_1, Q_3$ lie on strictly opposite sides of the line $Q_0Q_2$, so the two triangles have disjoint interiors inside $\conv(\Pcal)$.

For $m = 5$, let $H_5 := \conv\{Q_0, \dots, Q_4\}$. Because $F(X_0, \dots, X_4)$ is affine in each coordinate $X_r$ separately, its maximum over the compact product $H_5^5$ is achieved at some extreme-point $5$-tuple $\mathcal{V} = (V_0, \dots, V_4) \in (\ext H_5)^5$. If $\mathcal{V}$ repeats a vertex ($V_p = V_q$, $p \neq q$), then the cyclic distance in $\Z_5$ is either~$1$ (removing the zero edge collapses to $m = 4$) or~$2$ (say $V_0 = V_2$, where the back-and-forth ear $(V_0, V_1, V_0)$ contributes $\frac{1}{2}(V_0\times V_1 + V_1\times V_0) = 0$, collapsing to $m = 3$), both settled above. Otherwise $V_0, \dots, V_4$ are distinct, so $H_5$ is a strictly convex pentagon with counterclockwise vertices $A_0, \dots, A_4$, whence $[A_i A_j A_k] > 0$ for all $0 \le i < j < k \le 4$. Under the cyclic vertex-relabeling action $A_r \mapsto A_{(r+1)\bmod 5}$ of $\Z_5$, the $4! = 24$ directed $5$-cycles split into $8$ orbits ($1+1+5+5+5+5+1+1 = 24$). Seven orbits satisfy positive-triangle polynomial identities:
\begin{align*}
  (A_0,A_1,A_2,A_3,A_4):\;& \area(H_5)-F = 0, \\
  (A_0,A_4,A_3,A_2,A_1):\;& \area(H_5)-F = 2\area(H_5) > 0, \\
  (A_0,A_1,A_2,A_4,A_3):\;& \area(H_5)-F = [A_0A_3A_4]+[A_2A_3A_4] > 0, \\
  (A_0,A_1,A_3,A_4,A_2):\;& \area(H_5)-F = [A_0A_2A_4]+[A_1A_2A_3] > 0, \\
  (A_0,A_1,A_4,A_3,A_2):\;& \area(H_5)-F = [A_0A_2A_3]+[A_0A_3A_4]+[A_1A_2A_4]+[A_2A_3A_4] > 0, \\
  (A_0,A_2,A_1,A_4,A_3):\;& \area(H_5)-F = [A_0A_1A_2]+[A_0A_3A_4]+[A_1A_2A_4]+[A_2A_3A_4] > 0, \\
  (A_0,A_3,A_1,A_4,A_2):\;& \area(H_5)-F = [A_0A_1A_2]+[A_0A_2A_3]+[A_0A_2A_4]+[A_1A_3A_4] > 0.
\end{align*}
For the sole remaining orbit---the counterclockwise pentagram $(A_0,A_2,A_4,A_1,A_3)$---apply an orientation-preserving affine map sending $A_0 \mapsto (0,0)$, $A_1 \mapsto (1,0)$, $A_4 \mapsto (0,1)$, and write $A_2 = (x_2, y_2)$, $A_3 = (x_3, y_3)$. Setting the strictly positive quantities $a := 2[A_0A_1A_2] = y_2$, $b := 2[A_0A_3A_4] = x_3$, $u := 2[A_1A_2A_4] = x_2+y_2-1$, and $v := 2[A_1A_3A_4] = x_3+y_3-1$, direct expansion gives $\Delta_{123} := 2[A_1A_2A_3] = uv - av - bu + u > 0$, $\Delta_{234} := 2[A_2A_3A_4] = uv - av - bu + v > 0$, and
\[
  2\bigl(\area(H_5) - F(A_0,A_2,A_4,A_1,A_3)\bigr) \;=\; uv - av - bu + a + b.
\]
If $u \le a+b$, this equals $\Delta_{123} + (a+b-u) > 0$; if $v \le a+b$, it equals $\Delta_{234} + (a+b-v) > 0$; if both $u > a+b$ and $v > a+b$, substituting $s = u-a-b > 0$ and $t = v-a-b > 0$ yields $as + bt + st + a + b > 0$.

(ii) The first condition confines all rays $\overrightarrow{Q_0 Q_r}$ ($r \ge 2$) to the open half-plane $\theta_r \in (0, \pi)$ measured counterclockwise from $\overrightarrow{Q_0 Q_1}$; the second enforces $0 = \theta_1 < \theta_2 < \dots < \theta_{m-1} < \pi$, so the $m-2$ open triangles $\triangle Q_0 Q_r Q_{r+1}$ ($1 \le r \le m-2$) are pairwise disjoint inside $\conv(\Pcal)$ and sum to $F(\Pcal)$.

(iii) Since $Q_0 \neq Q_j$, the line $Q_0 Q_j$ partitions $\R^2$ into two closed half-planes $H^-, H^+$ with disjoint interiors containing $\conv(\Pcal_1)$ and $\conv(\Pcal_2)$, respectively, while the closing chords $Q_j \to Q_0$ and $Q_0 \to Q_j$ cancel in $F(\Pcal) = F(\Pcal_1) + F(\Pcal_2) \le \area(\conv(\Pcal_1)) + \area(\conv(\Pcal_2)) \le \area(\conv(\Pcal))$.
\end{proof}

We next prove the new geometric lemma powering the $9$D branch-and-bound speedup at $\astar = 0.24$.

\begin{lemma}[Broadworm Width-Deficit Certificate]\label{lem:wdef}
Let $C' \subset \R^2$ be a compact convex set containing both a ring $\Pcal = (Q_0, \dots, Q_{m-1})$ satisfying Lemma~\ref{lem:shoelace} and an isometric copy of $\Wcal$ (so $\width_u(C') \ge \bpoly$ for every $u \in S^1$). Fix an angle $g \in \R$, unit normal $u := (\cos g, \sin g)$, and right-hand unit tangent $\tau := (\sin g, -\cos g)$ (so $\tau \times u = +1$), and define coordinates $X(p) := p\cdot\tau$, $Y(p) := p\cdot u$. Suppose three distinct vertices $t_1, t_2, t_3 \in \Pcal$ and three distinct vertices $b_1, b_2, b_3 \in \Pcal$ satisfy:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em, itemsep=1pt]
  \item \emph{Supporting cap edges:} for every $q \in \Pcal$ and every edge $(e_a, e_b)$ in $\{(t_1, t_2),\allowbreak (t_2, t_3),\allowbreak (b_1, b_2),\allowbreak (b_2, b_3)\}$, one has $(e_b - e_a)\times(q - e_a) \ge 0$;
  \item \emph{Cap geometry:} the lateral and vertical projections
  \begin{align*}
    d_{R,t} &:= X(t_1) - X(t_2) \ge 0, & d_{L,t} &:= X(t_2) - X(t_3) \ge 0, \\
    h_{R,t} &:= Y(t_2) - Y(t_1) > 0,   & h_{L,t} &:= Y(t_2) - Y(t_3) > 0, \\
    d_{L,b} &:= X(b_2) - X(b_1) \ge 0, & d_{R,b} &:= X(b_3) - X(b_2) \ge 0, \\
    h_{L,b} &:= Y(b_1) - Y(b_2) > 0,   & h_{R,b} &:= Y(b_3) - Y(b_2) > 0,
  \end{align*}
  yield positive cap slopes
  \begin{align*}
    c_+ &:= \min\!\left(d_{L,t} + \frac{h_{L,t} d_{R,t}}{h_{R,t}},\; d_{R,t} + \frac{h_{R,t} d_{L,t}}{h_{L,t}}\right) > 0, \\
    c_- &:= \min\!\left(d_{R,b} + \frac{h_{R,b} d_{L,b}}{h_{L,b}},\; d_{L,b} + \frac{h_{L,b} d_{R,b}}{h_{R,b}}\right) > 0;
  \end{align*}
  \item \emph{Top/bottom outer-triangle separation:} all four conditions hold:
  \begin{align*}
    \bigl(Y(t_1) \ge Y(b_1)\ \lor\ X(t_2) \ge X(b_2)\bigr), \qquad & Y(t_1) \ge Y(b_3), \\
    Y(t_3) \ge Y(b_1), \qquad & \bigl(Y(t_3) \ge Y(b_3)\ \lor\ X(b_2) \ge X(t_2)\bigr).
  \end{align*}
\end{enumerate}
Then for every real constant $c$ with $0 \le c \le \min(c_+, c_-)$, unconditionally (regardless of whether $\bpoly - (Y(t_2) - Y(b_2))$ is positive or negative),
\begin{equation}\label{eq:wdef}
  \area(C') \;\ge\; F(\Pcal) \;+\; \frac{c}{2}\bigl(\bpoly - (t_2 - b_2)\cdot u\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Set $P := \conv(\Pcal) \subseteq C'$. By Lemma~\ref{lem:shoelace}, $F(\Pcal) \le \area(P)$. In the positively oriented orthonormal frame $(\tau, u)$, supporting condition~(1) for $t_1 \to t_2$ and $t_2 \to t_3$ states that every $q = (X, Y) \in P$ obeys
\begin{equation}\label{eq:top-halfplanes}
  h_{R,t}(X - X(t_2)) + d_{R,t}(Y - Y(t_2)) \le 0, \qquad
  -h_{L,t}(X - X(t_2)) + d_{L,t}(Y - Y(t_2)) \le 0.
\end{equation}
Taking $h_{L,t}$ times the first plus $h_{R,t}$ times the second gives $(h_{L,t}d_{R,t} + h_{R,t}d_{L,t})(Y - Y(t_2)) \le 0$. Since $c_+ > 0$ implies $d_{R,t} + d_{L,t} > 0$ and hence $h_{L,t}d_{R,t} + h_{R,t}d_{L,t} > 0$, we obtain $Y(q) \le Y(t_2)$ for all $q \in P$; symmetrically, $Y(q) \ge Y(b_2)$ for all $q \in P$. Thus $w_P(u) := Y(t_2) - Y(b_2) = (t_2 - b_2)\cdot u$ is the exact width of $P$ in direction~$u$.

If $\bpoly - w_P(u) \le 0$, then since $c \ge 0$, the right-hand side of~\eqref{eq:wdef} is at most $F(\Pcal) \le \area(P) \le \area(C')$. Assume therefore that $\bpoly > w_P(u)$. Because $C'$ contains a rigid copy of $\Wcal$, there exist $A_+, A_- \in C'$ with $Y(A_+) - Y(A_-) \ge \bpoly$. Set $\delta_+ := \max(0, Y(A_+) - Y(t_2)) \ge 0$ and $\delta_- := \max(0, Y(b_2) - Y(A_-)) \ge 0$; then $\delta_+ + \delta_- \ge \bpoly - w_P(u) > 0$.

When $\delta_+ > 0$, write $\xi := X(A_+) - X(t_2)$. The signed areas of the outer triangles $\triangle(t_1, A_+, t_2)$ and $\triangle(t_2, A_+, t_3)$ outside $P$ are $A_R(\xi) := \frac{1}{2}(h_{R,t}\xi + d_{R,t}\delta_+)$ and $A_L(\xi) := \frac{1}{2}(-h_{L,t}\xi + d_{L,t}\delta_+)$. Define $T_R := \triangle(t_1, A_+, t_2)$ if $A_R(\xi) > 0$ (and $\emptyset$ otherwise), and $T_L := \triangle(t_2, A_+, t_3)$ if $A_L(\xi) > 0$ (and $\emptyset$ otherwise). By~\eqref{eq:top-halfplanes}, $T_R^\circ$ and $T_L^\circ$ lie in the open exterior half-planes of $t_1 \to t_2$ and $t_2 \to t_3$, so they are disjoint from $P$, disjoint from each other (separated by the ray $t_2 \to A_+$), and contained in $C'$ by convexity. Moreover, $\xi \mapsto \max(A_R(\xi), 0) + \max(A_L(\xi), 0)$ is piecewise linear and convex with breakpoints $\xi_1 = -\frac{d_{R,t}}{h_{R,t}}\delta_+ \le 0$ and $\xi_2 = \frac{d_{L,t}}{h_{L,t}}\delta_+ \ge 0$, attaining its global minimum at $\xi_1$ or $\xi_2$:
\[
  \area(T_R \cup T_L) = \max(A_R(\xi), 0) + \max(A_L(\xi), 0) \;\ge\; \min\bigl(A_L(\xi_1), A_R(\xi_2)\bigr) \;=\; \frac{c_+}{2}\delta_+.
\]
By $180^\circ$ symmetry, when $\delta_- > 0$, the outer bottom triangles $B_L \subseteq \triangle(b_1, b_2, A_-)$ and $B_R \subseteq \triangle(b_2, b_3, A_-)$ lie in $C' \setminus P$, have disjoint interiors, and satisfy $\area(B_L \cup B_R) \ge \frac{c_-}{2}\delta_-$.

It remains to verify that $(T_R^\circ \cup T_L^\circ) \cap (B_L^\circ \cup B_R^\circ) = \emptyset$ (Figure~\ref{fig:wdef}). Every point $(X, Y)$ in $T_R^\circ, T_L^\circ, B_L^\circ, B_R^\circ$ satisfies $Y > Y(t_1)$, $Y > Y(t_3)$, $Y < Y(b_1)$, and $Y < Y(b_3)$, respectively. Thus $Y(t_1) \ge Y(b_3)$ separates $T_R^\circ$ from $B_R^\circ$, and $Y(t_3) \ge Y(b_1)$ separates $T_L^\circ$ from $B_L^\circ$. For $(T_R^\circ, B_L^\circ)$, if $Y(t_1) \ge Y(b_1)$ they are separated by a horizontal line; otherwise hypothesis~(3) gives $X(t_2) \ge X(b_2)$. Suppose $(X, Y) \in T_R^\circ \cap B_L^\circ$: since $b_1, t_1 \in P$ and $t_2, b_2$ are the global $Y$-extrema of $P$, we have $Y(b_2) \le Y(t_1) < Y < Y(b_1) \le Y(t_2)$. On $T_R^\circ$ (the negation of the first inequality in~\eqref{eq:top-halfplanes}), $Y < Y(t_2)$ and $d_{R,t} \ge 0$ force $h_{R,t}(X - X(t_2)) > -d_{R,t}(Y - Y(t_2)) \ge 0$, hence $X > X(t_2)$; on $B_L^\circ$ (the open exterior half-plane of $b_1 \to b_2$), $Y > Y(b_2)$ and $d_{L,b} \ge 0$ force $h_{L,b}(X - X(b_2)) < -d_{L,b}(Y - Y(b_2)) \le 0$, hence $X < X(b_2)$, contradicting $X(t_2) \ge X(b_2)$. The pair $(T_L^\circ, B_R^\circ)$ under $X(b_2) \ge X(t_2)$ is symmetric. Therefore $P$, $T_R \cup T_L$, and $B_L \cup B_R$ are pairwise interior-disjoint subsets of $C'$, giving
\[
  \area(C') \;\ge\; \area(P) + \frac{c_+}{2}\delta_+ + \frac{c_-}{2}\delta_- \;\ge\; F(\Pcal) + \frac{c}{2}(\delta_+ + \delta_-) \;\ge\; F(\Pcal) + \frac{c}{2}\bigl(\bpoly - (t_2 - b_2)\cdot u\bigr). \qedhere
\]
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=0.66, >=Stealth,
  vtx/.style={circle, fill=black, inner sep=1.1pt},
  lbl/.style={font=\scriptsize}
]
  \coordinate (t1) at (2.1, 1.3);
  \coordinate (t2) at (0.3, 2.2);
  \coordinate (t3) at (-2.0, 1.4);
  \coordinate (b1) at (-1.9, -1.2);
  \coordinate (b2) at (-0.2, -2.1);
  \coordinate (b3) at (2.0, -1.3);
  \coordinate (Ap) at (0.75, 3.15);
  \coordinate (Am) at (-0.70, -3.05);

  \fill[orange!26] (t1) -- (Ap) -- (t2) -- cycle;
  \fill[orange!15] (t2) -- (Ap) -- (t3) -- cycle;
  \fill[teal!22] (b1) -- (b2) -- (Am) -- cycle;
  \fill[teal!13] (b2) -- (b3) -- (Am) -- cycle;
  \fill[blue!11] (t1) -- (t2) -- (t3) -- (b1) -- (b2) -- (b3) -- cycle;

  \draw[gray!65, densely dotted] ($(t1)!-0.22!(t2)$) -- ($(t1)!1.38!(t2)$);
  \draw[gray!65, densely dotted] ($(t3)!-0.18!(t2)$) -- ($(t3)!1.35!(t2)$);
  \draw[gray!65, densely dotted] ($(b1)!-0.20!(b2)$) -- ($(b1)!1.35!(b2)$);
  \draw[gray!65, densely dotted] ($(b3)!-0.20!(b2)$) -- ($(b3)!1.35!(b2)$);

  \draw[orange!75!black, thick] (t1) -- (Ap) -- (t3);
  \draw[orange!75!black, dashed] (t2) -- (Ap);
  \draw[teal!70!black, thick] (b1) -- (Am) -- (b3);
  \draw[teal!70!black, dashed] (b2) -- (Am);

  \draw[blue!70!black, line width=1.1pt] (t1) -- (t2) -- (t3) -- (b1) -- (b2) -- (b3) -- cycle;

  \foreach \p in {t1,t2,t3,b1,b2,b3} \node[vtx] at (\p) {};
  \node[circle, fill=orange!80!black, inner sep=1.3pt] at (Ap) {};
  \node[circle, fill=teal!75!black, inner sep=1.3pt] at (Am) {};

  \node[lbl, right] at ($(t1)+(0.05,0)$) {$t_1$};
  \node[lbl, below] at ($(t2)+(0,-0.08)$) {$t_2$};
  \node[lbl, left]  at ($(t3)+(-0.05,0)$) {$t_3$};
  \node[lbl, left]  at ($(b1)+(-0.05,0)$) {$b_1$};
  \node[lbl, above] at ($(b2)+(0,0.08)$) {$b_2$};
  \node[lbl, right] at ($(b3)+(0.05,0)$) {$b_3$};
  \node[lbl, above] at ($(Ap)+(0,0.04)$) {$A_+ \in C'$};
  \node[lbl, below] at ($(Am)+(0,-0.04)$) {$A_- \in C'$};

  \node[font=\small\bfseries, blue!60!black] at (0.0, 0.0) {$P = \conv(\Pcal)$};
  \node[lbl, orange!75!black] at (1.05, 2.22) {$T_R$};
  \node[lbl, orange!75!black] at (0.02, 2.37) {$T_L$};
  \node[lbl, teal!70!black] at (-0.93, -2.12) {$B_L$};
  \node[lbl, teal!70!black] at (0.05, -2.28) {$B_R$};

  \draw[gray!55, dashed] (Ap) -- (5.35, 3.15);
  \draw[gray!55, dashed] (t2) -- (3.60, 2.2);
  \draw[gray!55, dashed] (b2) -- (3.60, -2.1);
  \draw[gray!55, dashed] (Am) -- (5.35, -3.05);

  \draw[<->, orange!75!black, thin] (3.45, 2.2) -- (3.45, 3.15) node[midway, right, font=\tiny] {$\delta_+$};
  \draw[<->, blue!65!black, thin] (3.45, -2.1) -- (3.45, 2.2) node[midway, right, font=\tiny] {$w_P(u)$};
  \draw[<->, teal!70!black, thin] (3.45, -3.05) -- (3.45, -2.1) node[midway, right, font=\tiny] {$\delta_-$};
  \draw[<->, red!70!black, semithick] (5.20, -3.05) -- (5.20, 3.15) node[midway, right, font=\scriptsize, text=red!70!black] {$\ge \bpoly$};

  \begin{scope}[xshift=-4.4cm, yshift=-0.2cm]
    \draw[->, thick] (0,0) -- (1.1,0) node[right, lbl] {$\tau$};
    \draw[->, thick] (0,0) -- (0,1.1) node[above, lbl] {$u$};
    \node[font=\tiny, gray!70!black] at (0.55,-0.45) {$\tau \times u = +1$};
  \end{scope}
\end{tikzpicture}
\caption{Geometry of the Broadworm Width-Deficit Certificate (Lemma~\ref{lem:wdef}) in the orthonormal frame $(\tau, u)$. Because $\width_u(C') \ge \bpoly > w_P(u) = (t_2 - b_2)\cdot u$, points $A_+, A_- \in C'$ protrude by $\delta_+ + \delta_- \ge \bpoly - w_P(u)$, creating outer triangles $T_R, T_L, B_L, B_R \subseteq C' \setminus P$ that are pairwise interior-disjoint and contribute at least $\frac{c_+}{2}\delta_+ + \frac{c_-}{2}\delta_- \ge \frac{c}{2}(\bpoly - w_P(u))$ in area.}
\label{fig:wdef}
\end{figure}

The rotation reduction and coefficient bound in the next lemma are Keller's~\cite[Lemma~3.6 and~(3.5)]{Keller2026}, and the weighted lists come from~\cite[\S 3.4]{Keller2026}; new here are the case of $N_B = 4$ bodies and the width-deficit terms.

\begin{lemma}[Local rotation centering and multiaffine degree-$2$ polynomial lower bounds]\label{lem:multiaffine}
Let $\B = \prod_{b=1}^{N_B}([\underline{\phi}_b, \overline{\phi}_b] \times [\underline{t}_{b,x}, \overline{t}_{b,x}] \times [\underline{t}_{b,y}, \overline{t}_{b,y}])$ ($N_B = 3$ in $9$D; $N_B = 4$ in $12$D with $\Usq$) have angle midpoints $\phi_{b,0}$ and half-widths $\rho_b := \max(\overline{\phi}_b - \phi_{b,0}, \phi_{b,0} - \underline{\phi}_b) < \frac{\pi}{2}$. Writing pre-rotated local vertices $v_a^{(0)} := R(\phi_{b,0})v_a$, local rotation variables $c_b := \cos(\phi_b - \phi_{b,0}) \in [\cos\rho_b, 1]$, $s_b := \sin(\phi_b - \phi_{b,0}) \in [-\sin\rho_b, \sin\rho_b]$, and centered normalized coordinates $(t_{b,x}, t_{b,y}, c_b, s_b)_{b=1}^{N_B} = (m_j + r_j z_j)_{j=1}^{4N_B}$ with $z = (z_1, \dots, z_{4N_B}) \in [-1,1]^{4N_B}$:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=1pt]
  \item For any same-body vertex pair $(a, a')$, $(R(\phi_b)v_a)\times(R(\phi_b)v_{a'}) = v_a \times v_{a'}$ cancels $c_b^2 + s_b^2$ analytically, so every edge cross product $P_a \times P_{a'}$, every three-point determinant $(P_{a_2} - P_{a_1})\times(P_{a_3} - P_{a_1})$, every linear projection $P_a \cdot u$ ($u \in S^1$), and every convex combination $\sum_{i=1}^n \lambda_i\bigl(F(\Pcal_i) + \frac{c_i}{2}(\bpoly - (P_{t_{2,i}} - P_{b_{2,i}})\cdot u_i)\bigr)$ (with vertex indices $t_{2,i}, b_{2,i} \in \{0,\dots,16\}$ and unit directions $u_i \in S^1$) is a square-free multiaffine degree-$2$ polynomial $\widetilde{F}(z) = A_0 + \sum_{j=1}^{4N_B} A_j z_j + \sum_{1 \le j < k \le 4N_B} A_{jk} z_j z_k$.
  \item Whenever real coefficients are enclosed by intervals $A_0 \in [\underline{A}_0, \overline{A}_0]$, $A_j \in [\underline{A}_j, \overline{A}_j]$, $A_{jk} \in [\underline{A}_{jk}, \overline{A}_{jk}]$,
  \[
    \inf_{z \in [-1,1]^{4N_B}} \widetilde{F}(z) \;\ge\; \underline{A}_0 - \sum_{j=1}^{4N_B} \max(|\underline{A}_j|, |\overline{A}_j|) - \sum_{1 \le j < k \le 4N_B} \max(|\underline{A}_{jk}|, |\overline{A}_{jk}|).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Immediate from $P_a = t_b + (c_b v_{a,x}^{(0)} - s_b v_{a,y}^{(0)},\; s_b v_{a,x}^{(0)} + c_b v_{a,y}^{(0)})$, the cross-body bilinearity of $P_a \times P_{a'}$, the same-body identity $(t_b + R(\phi_b)v_a)\times(t_b + R(\phi_b)v_{a'}) = t_b \times R(\phi_b - \phi_{b,0})(v_{a'}^{(0)} - v_a^{(0)}) + v_a \times v_{a'}$, and the triangle inequality over $|z_j| \le 1$, $|z_j z_k| \le 1$. When $\lambda_i > 0$, $\sum_{i=1}^n \lambda_i = 1$, and each term is certified valid on $\B$ by Lemmas~\ref{lem:shoelace} and~\ref{lem:wdef}, $\inf_{z} \widetilde{F}(z) \ge \astar$ contradicts $\area(C') < \astar$ throughout $\B$.
\end{proof}

\paragraph{Continuous-to-finite box soundness.}
Every analytical hypothesis in Lemmas~\ref{lem:diam}, \ref{lem:shoelace}, \ref{lem:wdef}, and~\ref{lem:multiaffine} is verified \emph{uniformly over the entire continuous parameter box $\B$}, never merely at discrete sample points: pairwise vertex separation ($\norm{P_a - P_b}_2 \ge \DBW$ or disjoint coordinate enclosures for $Q_0 \neq Q_j$) is checked from outward interval coordinate enclosures $[x_a^{\mathrm{lo}}, x_a^{\mathrm{hi}}] \times [y_a^{\mathrm{lo}}, y_a^{\mathrm{hi}}]$; every three-point cross-product sign in Lemma~\ref{lem:shoelace}(ii)--(iii) and Lemma~\ref{lem:wdef}(1) is certified via the uniform $\ell_1$ lower bound of Lemma~\ref{lem:multiaffine}(ii) on the corresponding square-free degree-$2$ multiaffine determinant; and every linear projection inequality, slope lower bound $c_\pm$, and outer-triangle separation test in Lemma~\ref{lem:wdef}(2)--(3) is certified via the exact multiaffine interval projection bounds of Lemma~\ref{lem:multiaffine}(ii). Combined with closed-overlap domain contraction (pruning a coordinate tail $[\mathrm{tc}, \mathrm{hi}]$ or $[\mathrm{lo}, \mathrm{tc}]$ only after certifying that tail independently, then shrinking the remaining box with closed overlap at $\mathrm{tc}$), exact midpoint bisection with closed overlap at $\mathrm{mid}$, and lazy $12$D lifting attaching $\Usq$'s full $D_4$-reduced domain $[0, \pi/2] \times [-X_{\max}, X_{\max}] \times [-Y_{\max}, Y_{\max}]$, every finite certified search tree rigorously eliminates the entire continuous parameter domain without gaps (see Appendix~\ref{app:interval}(iv)). The box-subdivision and certificate framework follows~\cite[\S\S 3.4--3.5]{Keller2026}; the lazy $12$D lifting, the width-deficit terms, and the integer certificate format are new here.

\begin{proposition}[Coupled $9$D $\to$ Lazy-$12$D exhaustive certification of Regions~L and~R]\label{prop:slivers}
The four sliver partitions Region~L, Region~R1, Region~R2A, and Region~R2B are covered by $6{,}144$ seamless $9$D root boxes ($1{,}024$ on L, $1{,}024$ on R1, $2{,}048$ on R2A, $2{,}048$ on R2B; Table~\ref{tab:slivers}). Every accepted $9$D/$12$D leaf and every pruned closed-overlap contraction tail is certified in pure \texttt{\_\_int128} arithmetic using Lemmas~\ref{lem:diam}, \ref{lem:shoelace}, \ref{lem:wdef}, and~\ref{lem:multiaffine}, with mandatory binary-tree conservation assertions $N_9 = 2(L_9 + H_{12}) - R_9$ and $N_{12} = 2L_{12} - H_{12}$. Exhausting all four partitions certifies $50{,}129{,}825$ exact $9$D leaves ($100{,}788{,}248$ $9$D nodes) and $267{,}371$ lazy $12$D handoffs yielding $10{,}566{,}970$ exact $12$D leaves ($20{,}866{,}569$ $12$D nodes) in $500.90\text{\,s}$ online (\texttt{code/seal\_02400\_exact.cpp}) and is replayed from static gzipped certificates (\texttt{cert\_\{L,R1,R2A,R2B\}.bin.gz}, $969\text{\,MB}$ total) in $250.66\text{\,s}$ by the zero-float standalone verifier \texttt{code/verify\_cert.cpp} on a $122$-core AMD EPYC~9354 server (identical leaf and node counts across every partition).
\end{proposition}

\begin{remark}[Role of per-partition handoff tuning]\label{rem:handoff}
The runtime environment parameters \texttt{HO\_A0} and \texttt{HO\_REM} (lines~1936--1937 of \texttt{code/seal\_02400\_exact.cpp}) control only the heuristic threshold at which a $9$D box lifts to $12$D, with zero effect on mathematical soundness or source SHA-256. Regions~L, R2A, and R2B use \texttt{HO\_A0=0.00100}, \texttt{HO\_REM=0.00150} so boxes entering Keller's valley lift cleanly to $12$D (averaging $37$--$42$ $12$D leaves per handoff). Region~R1 uses the default \texttt{HO\_A0=-0.00500}, \texttt{HO\_REM=0.00020}: near $\phi_T \approx 0.8825$, floating-point experiments indicate that the five-worm family $\{L, T, \UK, \CK, \Usq\}$ without broadworm width-deficit attains a local minimum of about $0.239956 < 0.24$, whereas, numerically, $\Wcal$ imposes a width deficit of about $+0.0013$, which Lemma~\ref{lem:wdef} certifies in $9$D (numerically $\ge 0.24021$) with zero $12$D handoffs.
\end{remark}

\begin{table}[!ht]
\centering
\caption{Completed exhaustive $9$D $\to$ Lazy-$12$D certification across Regions~L, R1, R2A, and R2B (\texttt{code/seal\_02400\_exact.cpp}, $\astar = 0.240000000000$, $122$-core AMD EPYC~9354; verbatim counts from \texttt{logs/seal\_02400\_\{L,R1,R2A,R2B\}.log}). Every row satisfies $N_9 = 2(L_9 + H_{12}) - R_9$ and $N_{12} = 2L_{12} - H_{12}$.}
\label{tab:slivers}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
\textbf{Part.} & \textbf{$\phi_T$ interval} & \textbf{$R_9$} & \textbf{9D leaves $L_9$} & \textbf{12D HO $H_{12}$} & \textbf{12D leaves $L_{12}$} & \textbf{Total nodes} & \textbf{Time (s)} \\
\midrule
L     & $[0,\; 0.170000000000]$ & $1{,}024$ & $3{,}026{,}390$ & $45$ & $1{,}792$ & $6{,}055{,}385$ & $15.51$ \\
R1    & $[0.877197551196,\; 0.962197551197]$ & $1{,}024$ & $27{,}608{,}045$ & $0$ & $0$ & $55{,}215{,}066$ & $245.75$ \\
R2A   & $[0.962197551196,\; 1.004697551197]$ & $2{,}048$ & $8{,}776{,}227$ & $126{,}554$ & $4{,}646{,}121$ & $26{,}969{,}202$ & $101.04$ \\
R2B   & $[1.004697551196,\; 1.047197551197]$ & $2{,}048$ & $10{,}719{,}163$ & $140{,}772$ & $5{,}919{,}057$ & $33{,}415{,}164$ & $138.60$ \\
\midrule
\textbf{Total} & \textbf{All slivers ($32.5\%$)} & $\mathbf{6{,}144}$ & $\mathbf{50{,}129{,}825}$ & $\mathbf{267{,}371}$ & $\mathbf{10{,}566{,}970}$ & $\mathbf{121{,}654{,}817}$ & $\mathbf{500.90}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose for contradiction that a convex set $C \subset \R^2$ covers every arc in $\W_{26}$ under $E(2)$ and satisfies $\lambda_2(C) < \astar = 0.24$. Since $C$ contains an isometric copy of $\Wcal$, Lemma~\ref{lem:diam} implies $\diam(C) < \DBW < \infty$, so $C$ is bounded. Its closure $\overline{C}$ is therefore a compact convex set still covering $\W_{26}$, and because the boundary $\partial C$ of any bounded convex set in $\R^2$ has $2$-dimensional Lebesgue measure zero, $\area(\overline{C}) = \lambda_2(\overline{C}) = \lambda_2(C) < \astar$. Applying Lemmas~\ref{lem:sym} and~\ref{lem:diam} to $\overline{C}$ reduces the problem to a normalized compact convex set $C'$ with $\phi_T \in [0, \pi/3] \subseteq [0, 1.047197551197]$ and centroids in $[-X_{\max}, X_{\max}] \times [-Y_{\max}, Y_{\max}]$. Propositions~\ref{prop:M1} and~\ref{prop:M0} eliminate Region~M ($[0.170, 0.877197551196]$), and Proposition~\ref{prop:slivers} eliminates Regions~L, R1, R2A, and R2B, establishing a contradiction in all cases. Since $\W_{26} \subset \mathcal{A}_1$, taking the infimum over all convex $E(2)$-universal covers yields $\alpha = M_{\pm} \ge 0.240000000000$.
\end{proof}

\section{Concluding Remarks}\label{sec:concluding}

Combined with Keller's quadrilateral cover~\cite{Keller2026}, Theorem~\ref{thm:main} gives $0.240000 \le \alpha = M_{\pm} \le 0.24633\dots$; for the orientation-preserving constant $M_{+}$, stronger bounds are already known ($M_{+} \ge 0.2414$~\cite{Tomar2026} and $M_{+} \ge 0.244450$~\cite{Cutler2026}). Two natural directions remain open. First, pushing the lower bound further---say toward $0.241$---may be reachable with the present architecture (we have not tested this) by enabling the Broadworm Width-Deficit Certificate (Lemma~\ref{lem:wdef}) inside the $12$D branch-and-bound stage (which already clears the Region~R1 minimum at $\phi_T \approx 0.8825$ in $9$D; cf.\ Remark~\ref{rem:handoff}), optimizing the $20$ rational cap-worms for higher thresholds, and selectively adding a sixth low-symmetry core witness targeting the post-$\Usq$ five-worm valleys. Second, because our standalone zero-float verifier \texttt{code/verify\_cert.cpp} already consumes an explicit static certificate stream (\texttt{MW24CERT}~v1) using strictly signed integer arithmetic with no floating-point types or external libraries, porting it to a proof assistant such as Lean~4 would formally verify the computational part of the proof. A full formal proof of $\alpha \ge 0.24$ would also require formalizing Lemmas~\ref{lem:sym}--\ref{lem:multiaffine} and the reductions; Keller's Lean~4 formalization of his own framework~\cite{Keller2026} could serve as a starting point.

\appendix

\section{Zero-Float \texorpdfstring{\texttt{\_\_int128}}{\_\_int128} Arithmetic, Soundness Invariants, and Static Certificates}\label{app:interval}

{\emergencystretch=2em
All verified quantities in both the online prover (\texttt{code/seal\_02400\_exact.cpp}) and the standalone certificate verifier (\texttt{code/verify\_cert.cpp}) are represented in signed $128$-bit integer fixed-point arithmetic (\texttt{\_\_int128\_t}) at scale $S = 10^{12}$ with runtime assertions enabled (\texttt{-UNDEBUG}). In the two-layer certification architecture, floating-point arithmetic appears \emph{only} in the untrusted Layer-1 programs (\texttt{code/seal\_02400\_exact.cpp} and \texttt{code/emit\_cert.cpp}), where it only steers the search and proposes candidates; every accepted bound is certified in \texttt{\_\_int128}. The Layer-2 verifier (\texttt{code/verify\_cert.cpp}) contains zero \texttt{double}/\texttt{float} types, zero \texttt{<cmath>} calls, and zero heuristic search, and compiles cleanly under \texttt{-Wall -Wextra -Werror}.\par}

\begin{enumerate}[label=(\roman*), leftmargin=2.2em, itemsep=2pt]
  \item \emph{Exact signed directed multiplication and overflow guard.} For every product $a \cdot b$, \texttt{mul\_dn} and \texttt{mul\_up} (lines~60--69) assert $|a|, |b| < 10^{18}$, guaranteeing $|ab| < 10^{36} < \frac{1}{170}(2^{127}-1)$, and explicitly handle negative products $p = -q < 0$ via $-((q+S-1)/S) = \lfloor p/S \rfloor$ and $-(q/S) = \lceil p/S \rceil$ to eliminate C++ truncation-toward-zero bias.
  \item \emph{Alternating Taylor trigonometric brackets.} For $x \in [0, 2S]$ (asserted at entry in \texttt{cos\_lo\_0\_2}, \texttt{cos\_hi\_0\_2}, \texttt{sin\_hi\_0\_2}, lines~96--125), successive remainder terms satisfy $\hat{x}^2/((2m+1)(2m+2)) \le 4/132 < 1$ ($m \ge 5$), so degree-$10$ lower and degree-$12$/$13$ upper truncations with outward termwise rounding give rigorous enclosures. General intervals are reduced modulo $2[\underline{\pi}, \overline{\pi}]$ outward into $[-\overline{\pi}, \overline{\pi}]$, reflected via $\cos|x| = -\cos|\pi - |x||$ with \texttt{iv\_abs(\{PI\_LO - ax.hi, PI\_HI - ax.lo\})} whenever the midpoint exceeds $1.6S$, and widened by the exact integer radius $r$ using $|\cos'| \le 1$.
  \item \emph{Outward vertex enclosures.} All irrational and non-terminating local vertex coordinates ($T$'s $\sqrt{3}$, $\UK$'s $\beta_U = \frac{11\pi}{24}$ cosines/sines and centroid shift, $\CK$'s $\sqrt{8745}/1024$, and $\Usq$'s $\pm\frac{1}{6}$) are initialized as rigorous intervals \texttt{PtIv} in \texttt{PlacedSetup::init} (lines~721--776) and propagated through \texttt{same\_cross}, \texttt{u0}, and all multiaffine polynomial coefficients.
  \item \emph{Closed-overlap contraction, splitting, and topological static certificate replay.} Every domain contraction tail certifies $[\mathrm{tc}, \mathrm{hi}]$ or $[\mathrm{lo}, \mathrm{tc}]$ and shrinks the remaining box to $[\mathrm{lo}, \mathrm{tc}]$ or $[\mathrm{tc}, \mathrm{hi}]$ (closed overlap at $\mathrm{tc}$, zero gap). Every $3$D/$9$D/$12$D binary split asserts $\mathrm{lo} < \mathrm{mid} < \mathrm{hi}$ and overlaps at $\mathrm{mid}$. In the static \texttt{MW24CERT}~v1 format, each chunk encodes a pre-order DFS tree of splits, contractions, $12$D handoffs, leaf certificates (with explicit Lemma~\ref{lem:shoelace} fan/chord witness proofs and Lemma~\ref{lem:wdef} cap/tilt parameters), and deferred child-chunk references (\texttt{OP\_DEFER}) emitted strictly in parent-before-child topological order. The standalone verifier initializes a \texttt{pending} map with the exact $R_9$ root boxes, verifies every chunk once against its derived box (rejecting duplicate, orphan, truncated, or trailing bytes), and asserts \texttt{pending.empty()} alongside exact full-binary-tree node conservation $N_9 = 2(L_9 + H_{12}) - R_9$ and $N_{12} = 2L_{12} - H_{12}$ before exiting with status~$0$.
\end{enumerate}

\section{Lemma-to-Code Audit Map and SHA-256 Manifest}\label{app:audit}

{\emergencystretch=3em
Table~\ref{tab:audit-map} links every analytical step of this paper to its exact implementation in \texttt{code/seal\_02400\_exact.cpp} and to its test in \texttt{code/verify\_primitives\_fuzz.cpp}, which \texttt{\#include}s that prover source. The standalone checker \texttt{code/verify\_cert.cpp} re-implements the leaf checks: \texttt{certify\_W\_cal24} and \texttt{verify\_region\_M1} ($\Wcal$ and Region~M1), \texttt{verify\_region\_M0\_cert} (Region~M0 replay), \texttt{verify\_geom\_stream} (fan and chord geometry checks), \texttt{verify\_cand\_term} (candidate terms, including the width-deficit term), \texttt{verify\_leaf\_op} (leaf operations), and \texttt{verify\_dfs\_9d}, \texttt{verify\_dfs\_12d}, and \texttt{verify\_sliver\_cert} ($9$D/$12$D tree replay with its coverage bookkeeping). The fuzz suites test the prover's primitives, which the checker shares.\par}

\begin{table}[!ht]
\centering
\caption{Lemma-to-code audit map linking every certified proof step to exact functions and line ranges.}
\label{tab:audit-map}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} @{}}
\toprule
\textbf{Paper Result / Step} & \textbf{Online prover (\texttt{seal\_02400\_exact.cpp})} & \textbf{Test (\texttt{verify\_primitives\_fuzz.cpp})} \\
\midrule
Fixed-point \& \texttt{isqrt} (App.~\ref{app:interval}(i)) & \texttt{mul\_dn/up}, \texttt{iv\_*}, \texttt{isqrt\_floor/ceil} (L60--94) & Suite 1/6: exact floor/ceil on boundaries + $200{,}000$ signed pairs \\
Trig.\ brackets (App.~\ref{app:interval}(ii)) & \texttt{cos\_lo/hi\_0\_2}, \texttt{sin\_hi\_0\_2}, \texttt{*\_point\_iv} (L96--142) & Suite 2/6: $20{,}000+$ random \& $\pm\pi, 1.6, \pi/2$-straddling intervals \\
Broadworm $\Wcal$ (Sec.~\ref{sec:witnesses}) & \texttt{certify\_W\_cal24} (L148--188) & Suite 3/6: $\bpoly = 0.438683098484$ \& $\UK$ vertex check \\
Region~M1 ($9$ $1$D slabs, Prop.~\ref{prop:M1}) & \texttt{CapWorm::init}, \texttt{certify\_region\_M1} (L190--298, L654--665) & Full verbatim run in \texttt{logs/seal\_02400\_M.log} ($\ge 0.2400444$) \\
Region~M0 ($3$D octree, Prop.~\ref{prop:M0}) & \texttt{certify\_region\_M0\_3D} (L303--646, L668--682) & Full verbatim run in \texttt{logs/seal\_02400\_M.log} ($48{,}499$ leaves) \\
$17$-vertex init \& \texttt{BoxFrameT} (Lem.~\ref{lem:multiaffine}) & \texttt{PlacedSetup::init} (L721--776), \texttt{BoxFrameT} (L844--886) & Suite 4/6: $300$ $12$D boxes $\times 50$ pts ($15{,}000$ checks) \\
Multiaffine cross \& proj.\ (Lem.~\ref{lem:multiaffine}) & \texttt{add\_edge\_cross} (L985--1038), \texttt{add\_proj\_term} (L1075--1091) & Suite 4/6: exact shoelace \& \texttt{tri\_det\_poly} LB checks \\
Shoelace geom.\ checks (Lem.~\ref{lem:shoelace}) & \texttt{verify\_list\_geom\_exact} (L1186--1248) & Suite 5/6: $30{,}000$ $m=6\dots 10$ rings ($149$ over-hull $\to 0$ false positives) \\
Width-deficit cert.\ (Lem.~\ref{lem:wdef}) & \texttt{build\_cand\_poly\_exact} (L1251--1329) & Suite 6/6: $1{,}554$ boxes ($84$ deficit $>0$, $38{,}850$ adversarial checks $\to 0$ false positives) \\
$9$D$\to 12$D B\&B \& queue (Prop.~\ref{prop:slivers}) & \texttt{process\_box\_T} (L1382--1977), \texttt{certify\_valley\_box12} (L1980--2016), \texttt{main} (L2019--2238) & Full verbatim logs \texttt{logs/seal\_02400\_\{L,R1,R2A,R2B\}.log} ($500.90\text{\,s}$ total) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Static certificate verification summary.}
Table~\ref{tab:certs} records the five compressed \texttt{MW24CERT}~v1 static certificates verified from gzip streams by \texttt{code/verify\_cert.cpp} (alongside direct zero-float certification of Region~M1 in $3.56\text{\,s}$, totaling $255.40\text{\,s}$ across all six regions; verbatim logs in \texttt{logs/verify\_cert\_*.log}).

\begin{table}[!ht]
\centering
\caption{Zero-float replay of static \texttt{MW24CERT}~v1 certificates by \texttt{code/verify\_cert.cpp} ($122$-core AMD EPYC~9354, \texttt{g++ -std=c++17 -O3 -pthread -UNDEBUG -Wall -Wextra -Werror}).}
\label{tab:certs}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrrrl@{}}
\toprule
\textbf{Reg.} & \textbf{Certificate archive} & \textbf{Raw / \texttt{.gz}} & \textbf{Chunks} & \textbf{Verified leaves} & \textbf{Replay (s)} & \textbf{SHA-256 (prefix)} \\
\midrule
M1  & \emph{Direct $9$-slab grid} & --- & --- & $9$ slabs & $3.56$ & \emph{Deterministic in \texttt{verify\_cert.cpp}} \\
M0  & \texttt{cert\_M0.bin.gz}  & $210\text{\,KB}$ / $23\text{\,KB}$  & $1{,}024$  & $48{,}499$     & $1.19$   & \texttt{ec246f8e19706f20\dots} \\
L   & \texttt{cert\_L.bin.gz}   & $103\text{\,MB}$ / $40\text{\,MB}$  & $38{,}836$ & $3{,}028{,}182$  & $7.38$   & \texttt{82113aebc8282b51\dots} \\
R1  & \texttt{cert\_R1.bin.gz}  & $1.3\text{\,GB}$ / $463\text{\,MB}$ & $98{,}946$ & $27{,}608{,}045$ & $128.56$ & \texttt{cf135eebdaf07402\dots} \\
R2A & \texttt{cert\_R2A.bin.gz} & $604\text{\,MB}$ / $211\text{\,MB}$ & $48{,}151$ & $13{,}422{,}348$ & $50.47$  & \texttt{02e12ad40c5af693\dots} \\
R2B & \texttt{cert\_R2B.bin.gz} & $729\text{\,MB}$ / $255\text{\,MB}$ & $59{,}027$ & $16{,}638{,}220$ & $64.25$  & \texttt{7e7a0dc4bbb7702e\dots} \\
\midrule
\textbf{Total} & \textbf{All $6$ regions} & $\mathbf{2.7\text{\,GB}}$ / $\mathbf{969\text{\,MB}}$ & $\mathbf{245{,}984}$ & $\mathbf{60{,}745{,}294}$ + $9$ slabs & $\mathbf{255.40}$ & \textbf{Full hashes in \texttt{CERT\_SHA256SUMS}} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{SHA-256 checksums of archived source files.}
\begin{itemize}[leftmargin=1.8em, itemsep=0pt, topsep=2pt, parsep=0pt]
  \item \texttt{code/verify\_cert.cpp} (standalone zero-float TCB verifier):\\{\scriptsize\texttt{9dd8db18ff811d26cdf6a986cf00b16f4ce5361a6d19328e0fdceaecfda20bb0}}
  \item \texttt{code/emit\_cert.cpp} (Layer-1 static certificate emitter):\\{\scriptsize\texttt{9851d754cc743d455f07e67ac6eb3e1619cd3fde3bcfde3ba033d36912798400}}
  \item \texttt{code/seal\_02400\_exact.cpp} (online prover):\\{\scriptsize\texttt{b76e68fea39b559e159a530cd16fbbccbda11923b656b7d0ea1e345b44dc3a40}}
  \item \texttt{code/verify\_primitives\_fuzz.cpp} (ASan/UBSan test harness):\\{\scriptsize\texttt{45b3ba83d8a9facb14f96d506617a09c2bdc0046d8609dbd0653ab185ff6e250}}
\end{itemize}

\paragraph{Code and data availability.}
The sources, logs, the Region~M0 certificate, and both SHA-256 manifests are publicly available at \url{https://github.com/nut109/moser-worm-02400-lower-bound} and permanently archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25318256}{\texttt{doi:10.5281/\allowbreak zenodo.25318256}}; standalone preprint archived at \href{https://doi.org/10.5281/zenodo.25318279}{\texttt{doi:10.5281/\allowbreak zenodo.25318279}}). All five certificates (\texttt{cert\_\{M0,L,R1,R2A,R2B\}.bin.gz}) are attached to Release~\texttt{v1.1.0} of that repository, with full hashes in \texttt{CERT\_SHA256SUMS}; \texttt{cert\_M0.bin.gz} is also tracked in the repository.

\end{document}